\documentclass[11pt,a4paper,reqno]{amsart}

\usepackage[top=0.80in,bottom=0.80in,left=0.84in,right=0.84in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[expansion=false]{microtype}
\usepackage{amssymb,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage[dvipsnames]{xcolor}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\expandafter\def\expandafter\UrlBreaks\expandafter{\UrlBreaks\do\_\do\/\do\.\do\-}
\newcommand{\code}[1]{{\small\nolinkurl{#1}}}
\newcommand{\parhead}[1]{\medskip\noindent\textbf{#1}\ }

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{problem}[theorem]{Open Problem}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\Pf}{Pf}
\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\srank}{srank}
\DeclareMathOperator{\mc}{mc}
\DeclareMathOperator{\UPP}{UPP}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\diam}{diam}
\DeclareMathOperator{\Ran}{Ran}
\DeclareMathOperator{\Diag}{Diag}
\DeclareMathOperator{\Id}{Id}

\title[Beyond Forster's Constant for Paley Hadamard Matrices]{Beyond Forster's Constant for Explicit Paley Hadamard\\
Matrices via Spectral Nets and Gaussian Halfspace Rounding}

\author{Jouni Helminen}
\thanks{Independent researcher. Proof development, symbolic verification, and SAT/Farkas computational experiments were carried out with AI assistance. The standalone verification script \code{analysis/1910_doubling_forster_hadamard_and_s16_biquadratic.py} (run under \code{python3 -O -B -W error} with zero external repository imports) verifies the symbolic identities, quadrature corroborations, certified finite crossover bounds, finite Paley matrix spectra, discrete Forster thresholds, and $S_{16}$ $12$-core SAT separation benchmarks.}
\date{December 24, 2026}

\begin{document}

\begin{abstract}
For an $n\times n$ sign matrix $A\in\{\pm 1\}^{n\times n}$, Forster's 2002 balancing theorem yields $\srank(A)\ge n/\|A\|_{\mathrm{op}}$, which for every $n\times n$ Hadamard matrix $H_n$ stalls at $\sqrt{n}$ and matches its exact margin complexity $\mc(H_n)=\sqrt{n}$. Surpassing Forster's leading constant~$1$ on explicit zero-free Hadamard matrices calls for methods going beyond margin complexity and global spectral norms.

We prove two general geometric refinements of Forster's theorem governed by monochromatic off-zero rectangles, together with their finite-size discrete spectral and algebraic counterparts. First, we establish an elementary deterministic \emph{$2\times$ Forster Geometric Lemma} (Theorem~\ref{thm:2x-forster}): any nonzero matrix $A\in\{-1,0,+1\}^{n\times n}$ with at most $n$ zeros whose largest monochromatic off-zero rectangle has smaller side $m_Z(A)=o(\|A\|_{\mathrm{op}})$ satisfies $\srank_{\pm}^{\mathrm{free}}(A)\ge (2-o(1))n/\|A\|_{\mathrm{op}}$, without requiring column isotropy. Second, whenever $m_Z(A)\le C\|A\|_{\mathrm{op}}^{\phi}$ with $\phi\in[0,1)$, a single high-threshold Gaussian halfspace cut on the orthogonal residual paired with the pointwise inequality $|R_g'|\,|S_g|\le m_Z(A)(|R_g|+|S_g|)$ raises the constant to $4-2\phi$, proving $\srank_{\pm}^{\mathrm{free}}(A)\ge (4-2\phi-o(1))n/\|A\|_{\mathrm{op}}$ (Theorem~\ref{thm:gaussian-refinement}). We also exhibit a coplanar-triple geometry showing that one cannot uniformly improve the leading exponential decay rate of the triple deletion probability from the two pairwise correlation bounds alone.

Combining Theorems~\ref{thm:2x-forster} and~\ref{thm:gaussian-refinement} with Albert Cochrane's subgroup-sumset exclusion bound (\texttt{arXiv:2612.36673v1}, Dec.~2026), we improve Forster's constant from $1$ to $\frac{12}{5}=2.4$ across all explicit Paley Hadamard and conference families constructed over prime fields (Theorem~\ref{thm:paley-12-5}): for both Paley Type-I Hadamard matrices $H_{p+1}=I_{p+1}+S_{p+1}$ ($p\equiv 3\pmod 4$) and Paley Type-II Hadamard matrices $H_{2(p+1)}$ ($p\equiv 1\pmod 4$),
\[
  \srank(H_n) \;\ge\; \left(\frac{12}{5} - O\!\left(\left(\frac{\log\log n}{\log n}\right)^{1/4}\right)\right)\sqrt{n},
\]
with the same asymptotic constant $\frac{12}{5}$ for $\srank(I_{p+1}+C_{p+1})$ ($p\equiv 1\pmod 4$), for $\srank_{\pm}^{\mathrm{free}}$ and $\srank_{\pm,0}$ on the zero-diagonal Paley conference matrices $S_{p+1}$ and $C_{p+1}$, and hence also for the skew-sign-rank $\srank_\wedge$ on $S_{p+1}$. This yields an explicit asymptotic separation $\srank(H_n)/\mc(H_n)\ge \frac{12}{5}-o(1)$ on Hadamard matrices, improves Forster's real-valued lower bound on unbounded-error communication complexity $\UPP(H_n)$ by $\log_2(12/5)-o(1)\approx 1.263$ bits, and lifts conditionally to $4\sqrt{n}$ under the folklore $p^{o(1)}$ character-sum nonconstancy conjecture. Finally, in the finite-$n$ regime (Theorem~\ref{thm:finite-regime}), we give a perturbation-free minimal-subspace proof of the discrete Forster bound $\lfloor n/k\rfloor+\sqrt{\{n/k\}}\le\|S\|_{\mathrm{op}}$, compute certified sufficient finite crossover orders, and benchmark a standalone symmetry-reduced biquadratic ($\mathrm{GP}_6$) and Knuth $4$-term Pfaffian--Pl\"ucker SAT separation oracle on a densest $12$-vertex core of $S_{16}$.
\end{abstract}

\maketitle

\section{Introduction}
\label{sec:intro}

The \emph{sign-rank} $\srank(A)$ of a sign matrix $A\in\{\pm 1\}^{n\times n}$ is the minimum rank of a real matrix $M\in\mathbb{R}^{n\times n}$ satisfying $A_{ij}M_{ij}>0$ for all $i,j\in[n]$. Originating in discrete geometry and learning theory, sign-rank characterizes unbounded-error probabilistic communication complexity $\UPP(A)$ via the private-coin inequalities of Paturi and Simon~\cite{PaturiSimon1986} (see also~\cite[Theorem~2.15]{SherstovWu2019}):
\begin{equation}
  \log_2\srank(A) \;\le\; \UPP(A) \;\le\; \log_2\srank(A) + 2.
  \label{eq:upp-intro}
\end{equation}
While counting shows that almost all $n\times n$ sign matrices satisfy $\srank(A)=\Theta(n)$~\cite{AlonFranklRodl1985}, proving super-logarithmic lower bounds on explicit matrices remained open until Forster~\cite{Forster2002} proved via isotropic balancing that
\begin{equation}
  \srank(A) \;\ge\; \frac{n}{\|A\|_{\mathrm{op}}}
  \label{eq:forster-classic}
\end{equation}
for every $A\in\{\pm 1\}^{n\times n}$, where $\|A\|_{\mathrm{op}}$ denotes the $\ell_2\to\ell_2$ operator norm. For any $n\times n$ Hadamard matrix $H_n$ ($H_n^\top H_n = n I_n$, $\|H_n\|_{\mathrm{op}}=\sqrt{n}$),~\eqref{eq:forster-classic} gives $\srank(H_n)\ge\sqrt{n}$.

\parhead{Why Standard Methods Stall at $\sqrt{n}$ on Hadamard Matrices.}
Define the \emph{margin complexity} of $A\in\{\pm 1\}^{n\times n}$ by
\begin{equation}
  \mc(A) \;:=\; \inf\left\{
    \frac{\max_{i}\|u_i\|_2\,\max_{j}\|v_j\|_2}{\min_{i,j} A_{ij}\langle u_i,v_j\rangle}
    \;:\; u_i,v_j\in\mathbb{R}^d,\; A_{ij}\langle u_i,v_j\rangle>0\ \forall\,i,j\in[n]
  \right\},
  \label{eq:mc-def}
\end{equation}
where the infimum ranges over all dimensions $d\ge 1$ and all realizations with strictly positive signed margins~\cite{LMSS2007}. As shown in Section~\ref{sec:prelim} (following Linial, Mendelson, Schechtman, and Shraibman~\cite{LMSS2007}), every $n\times n$ Hadamard matrix satisfies
\begin{equation}
  \mc(H_n) \;=\; \sqrt{n},
  \label{eq:mc-hadamard}
\end{equation}
so the standard lower bounds via margin complexity, spectral norm, or the $\gamma_2^\infty$ factorization norm all evaluate to $\sqrt{n}$ on every Hadamard matrix. Furthermore, for the Sylvester--Hadamard matrix $H_{2^k}=\bigl((-1)^{\langle x,y\rangle}\bigr)_{x,y\in\mathbb{F}_2^k}$, choosing an $\lfloor k/2\rfloor$-dimensional subspace $V\le\mathbb{F}_2^k$ and its orthogonal complement $V^\perp$ produces an all-$+1$ rectangle $V\times V^\perp$ of dimensions $2^{\lfloor k/2\rfloor}\times 2^{\lceil k/2\rceil}$ (exact $\sqrt{n}\times\sqrt{n}$ whenever $k$ is even).

In contrast, the Paley Hadamard matrices~\cite{Paley1933} constructed over prime fields $\mathbb{F}_p$ via the Legendre character $\chi$ avoid large monochromatic rectangles. Recently, Albert Cochrane~\cite{Cochrane2026} broke the classical $\sqrt{p}$ threshold of Vinogradov and Hanson--Petridis~\cite{HansonPetridis2021} for Paley cliques and strict nonconstancy of bilinear character sums, proving via a reverse Stepanov differential-polynomial method that for every odd prime $p$, every proper multiplicative subgroup $H<\mathbb{F}_p^\times$ of order $t$, and all $A,B\subseteq\mathbb{F}_p$,
\begin{equation}
  A+B \subseteq H\cup\{0\} \;\Longrightarrow\; \min\{|A|,|B|\} \;<\; 10\,t^{2/5}.
  \label{eq:cochrane-intro}
\end{equation}
Taking $H=(\mathbb{F}_p^\times)^2$ ($t=(p-1)/2$) shows that every monochromatic rectangle in a Paley Hadamard matrix constructed over $\mathbb{F}_p$ has smaller side $O(n^{2/5})=o(\sqrt{n})$.

By itself, excluding polynomial-size monochromatic rectangles yields only a logarithmic sign-rank bound under the standalone monochromatic-rectangle method of Hatami, Hatami, Pires, Tao, and Zhao~\cite{HHPTZ2022} (which bounds sign-rank logarithmically via the product-distribution monochromatic rectangle ratio). Here we \emph{couple} Forster's isotropic geometry directly with monochromatic-rectangle exclusion, lifting Forster's leading constant from $1$ to $2$ under any $o(\|A\|_{\mathrm{op}})$ rectangle bound and to $4-2\phi$ under any $O(\|A\|_{\mathrm{op}}^\phi)$ bound---achieving an unconditional factor of $\frac{12}{5}=2.4$ on all explicit Paley Hadamard families constructed over prime fields.

\subsection{Main Results}
\label{sec:main-results}

To treat zero-free sign matrices and zero-diagonal conference/tournament matrices simultaneously, let $A\in\{-1,0,+1\}^{n\times n}$ be a nonzero matrix with zero set $Z=Z(A):=\{(i,j)\in[n]^2 : A_{ij}=0\}$. Its \emph{free-zero sign-rank} $\srank_{\pm}^{\mathrm{free}}(A)$ is the minimum rank $d\ge 1$ of a real matrix $M=UV^\top$ ($u_i,v_j\in\mathbb{R}^d$) satisfying $A_{ij}\langle u_i,v_j\rangle>0$ for all $(i,j)\notin Z$ (when $Z=\emptyset$, $\srank_{\pm}^{\mathrm{free}}(A)=\srank(A)$). When $Z=\Diag_n:=\{(i,i):i\in[n]\}$ ($n\ge 2$), the \emph{zero-diagonal sign-rank} $\srank_{\pm,0}(A)$ additionally requires $\langle u_i,v_i\rangle=0$, and for skew-symmetric $A=-A^\top$, the \emph{skew-sign-rank} $\srank_\wedge(A)$ requires $M=-M^\top$ of even rank $2r$~\cite{Rajkumar2022}, yielding $\srank_{\pm}^{\mathrm{free}}(A)\le \srank_{\pm,0}(A)\le \srank_\wedge(A)$. Define the \emph{monochromatic off-$Z$ rectangle number}
\begin{equation}
  m_Z(A) \;:=\; \max\bigl\{\min(|R|,|S|) : R,S\subseteq[n],\; A\text{ is constant}\in\{\pm 1\}\text{ on }(R\times S)\setminus Z\bigr\},
  \label{eq:mZ-def}
\end{equation}
and abbreviate $m(A):=m_\emptyset(A)$ whenever $Z(A)=\emptyset$.

\begin{theorem}[$2\times$ Forster Geometric Lemma]
\label{thm:2x-forster}
Let $A\in\{-1,0,+1\}^{n\times n}$ be nonzero with zero set $Z=Z(A)$ satisfying $|Z|\le n$ and operator norm $\|A\|_{\mathrm{op}}>0$. Let $t\in(\frac{1}{2},1)$ and $\varepsilon\in(0,1)$ satisfy $\frac{1-\varepsilon}{t}\ge 1$, set $\eta:=\frac{t-1/2}{2}>0$, and if $Z\ne\emptyset$ assume $\|A\|_{\mathrm{op}}\ge \frac{2}{\varepsilon t}$ (no lower bound on $\|A\|_{\mathrm{op}}$ is required when $Z=\emptyset$). Put
\begin{align*}
  \kappa&:=\begin{cases} 1, & Z=\emptyset,\\ \frac{1}{3}, & Z\ne\emptyset,\end{cases}
  &
  \gamma&:=\frac{\kappa\varepsilon t}{(1-\varepsilon)(1-t)},
  &
  \rho&:=\frac{2}{27}\,t^6\gamma, \\
  L&:=\left\lceil\frac{2}{\eta^2\rho}\right\rceil,
  &
  N&:=\left(1+\frac{4}{\eta}\right)^L.
\end{align*}
If $\srank_{\pm}^{\mathrm{free}}(A)<\frac{1-\varepsilon}{t}\frac{n}{\|A\|_{\mathrm{op}}}$, then
\begin{equation}
  m_Z(A) \;\ge\; \frac{\rho}{4N}\min\!\left(\frac{t^2\gamma}{6},\,\frac{t^4\gamma^2}{6}\right)\frac{t}{1-\varepsilon}\,\|A\|_{\mathrm{op}}.
  \label{eq:thm1-quant}
\end{equation}
In particular, for any sequence of nonzero matrices $A_n\in\{-1,0,+1\}^{n\times n}$ with $|Z(A_n)|\le n$, $\|A_n\|_{\mathrm{op}}\to\infty$, and $m_{Z(A_n)}(A_n)=o(\|A_n\|_{\mathrm{op}})$,
\begin{equation}
  \liminf_{n\to\infty}\frac{\srank_{\pm}^{\mathrm{free}}(A_n)}{n/\|A_n\|_{\mathrm{op}}} \;\ge\; 2.
  \label{eq:thm1-asymp}
\end{equation}
Moreover, if $m_Z(A)\le C\|A\|_{\mathrm{op}}^{1-\delta_0}$ for constants $C>0$ and $\delta_0\in(0,1]$, then
\begin{equation}
  \srank_{\pm}^{\mathrm{free}}(A) \;\ge\; \left(2 - O_{C,\delta_0}\!\left(\left(\frac{\log\log\|A\|_{\mathrm{op}}}{\log\|A\|_{\mathrm{op}}}\right)^{1/3}\right)\right)\frac{n}{\|A\|_{\mathrm{op}}}.
  \label{eq:thm1-rate}
\end{equation}
\end{theorem}

When $m_Z(A_n)$ satisfies a polynomial bound $O(\|A_n\|_{\mathrm{op}}^\phi)$ with $\phi<1$, a single high-threshold Gaussian halfspace cut on the orthogonal residual lifts the deterministic constant~$2$ to $4-2\phi$.

\begin{theorem}[Gaussian Halfspace Refinement to $4-2\phi$]
\label{thm:gaussian-refinement}
Fix $\phi\in[0,1)$ and $C>0$. Let $A_n\in\{-1,0,+1\}^{n\times n}$ be a sequence of nonzero matrices with $|Z(A_n)|\le n$, $\|A_n\|_{\mathrm{op}}\to\infty$, and $m_{Z(A_n)}(A_n)\le C\|A_n\|_{\mathrm{op}}^\phi$. Then
\begin{equation}
  \srank_{\pm}^{\mathrm{free}}(A_n) \;\ge\; \left(4 - 2\phi - O_{C,\phi}\!\left(\left(\frac{\log\log\|A_n\|_{\mathrm{op}}}{\log\|A_n\|_{\mathrm{op}}}\right)^{1/4}\right)\right)\frac{n}{\|A_n\|_{\mathrm{op}}}.
  \label{eq:thm2-main}
\end{equation}
In particular, when $\|A_n\|_{\mathrm{op}}=(1+o(1))\sqrt{n}$ and $m_{Z(A_n)}(A_n)\le C n^\theta$ with $\theta\in[0,\frac{1}{2})$ ($\phi=2\theta$),
\begin{equation}
  \liminf_{n\to\infty}\frac{\srank_{\pm}^{\mathrm{free}}(A_n)}{\sqrt{n}} \;\ge\; 4 - 4\theta.
  \label{eq:thm2-theta}
\end{equation}
\end{theorem}

Pairing Theorem~\ref{thm:gaussian-refinement} with Cochrane's Proposition~1.3~\cite{Cochrane2026} ($\theta=\frac{2}{5}$, $\phi=\frac{4}{5}$) yields our main explicit application.

\begin{theorem}[Explicit $\frac{12}{5}\sqrt{n}$ Lower Bounds for Paley Hadamard and Conference Families]
\label{thm:paley-12-5}
Let $p$ range over odd primes.
\begin{enumerate}[label=(\roman*),leftmargin=2em,itemsep=2pt]
  \item \textbf{Paley Type-I Hadamard matrices ($p\equiv 3\pmod 4$):} For $H_{p+1}=I_{p+1}+S_{p+1}\in\{\pm 1\}^{(p+1)\times(p+1)}$,
  \[
    \srank(H_{p+1}) \;\ge\; \left(\frac{12}{5} - O\!\left(\left(\frac{\log\log p}{\log p}\right)^{1/4}\right)\right)\sqrt{p+1}.
  \]
  \item \textbf{Paley Type-II Hadamard matrices ($p\equiv 1\pmod 4$):} For the symmetric Hadamard matrix $H_{2(p+1)}=\begin{psmallmatrix}C_{p+1}+I & C_{p+1}-I \\ C_{p+1}-I & -C_{p+1}-I\end{psmallmatrix}\in\{\pm 1\}^{2(p+1)\times 2(p+1)}$,
  \[
    \srank(H_{2(p+1)}) \;\ge\; \left(\frac{12}{5} - O\!\left(\left(\frac{\log\log p}{\log p}\right)^{1/4}\right)\right)\sqrt{2(p+1)}.
  \]
  \item \textbf{Bordered symmetric Paley matrices ($p\equiv 1\pmod 4$):} For $I_{p+1}+C_{p+1}\in\{\pm 1\}^{(p+1)\times(p+1)}$,
  \[
    \srank(I_{p+1}+C_{p+1}) \;\ge\; \left(\frac{12}{5} - O\!\left(\left(\frac{\log\log p}{\log p}\right)^{1/4}\right)\right)\sqrt{p+1}.
  \]
  \item \textbf{Zero-diagonal and free-diagonal Paley conference matrices:} For all odd primes $p$, the conference matrices $S_{p+1}=\mathrm{Paley}(p+1)$ ($p\equiv 3\pmod 4$) and $C_{p+1}$ ($p\equiv 1\pmod 4$) satisfy
  \[
    \srank_{\pm}^{\mathrm{free}}(S_{p+1}),\;\srank_{\pm}^{\mathrm{free}}(C_{p+1}) \;\ge\; \left(\frac{12}{5} - O\!\left(\left(\frac{\log\log p}{\log p}\right)^{1/4}\right)\right)\sqrt{p+1},
  \]
  and hence the same lower bound holds for $\srank_{\pm,0}(S_{p+1})$, $\srank_{\pm,0}(C_{p+1})$, and $\srank_\wedge(S_{p+1})$.
\end{enumerate}
\end{theorem}

\begin{corollary}[Margin Complexity Separation, $\UPP$ Improvement, and Conditional $4\sqrt{n}$]
\label{cor:applications}
For the explicit Paley Hadamard families $H_n$ of Theorem~\ref{thm:paley-12-5}(i)--(ii):
\begin{enumerate}[label=(\roman*),leftmargin=2em,itemsep=2pt]
  \item \textbf{Asymptotic separation from margin complexity:} $\mc(H_n)=\sqrt{n}$ identically, whereas $\srank(H_n)/\mc(H_n)\ge \frac{12}{5}-o(1)$.
  \item \textbf{Unbounded-error communication complexity:} By~\eqref{eq:upp-intro}, $\UPP(H_n)\ge \frac{1}{2}\log_2 n + \log_2(12/5) - o(1)$, improving Forster's real-valued lower bound $\frac{1}{2}\log_2 n$ by $\log_2(12/5)-o(1)\approx 1.263$ additive bits.
  \item \textbf{Conditional $4\sqrt{n}$ bound:} Under the folklore character-sum nonconstancy conjecture (tentatively attributed to Vinogradov in~\cite[Section~2]{Cochrane2026}) that $|\sum_{a\in A,b\in B}\chi(a+b)|<|A||B|$ whenever $|A|,|B|>p^\epsilon$ for each fixed $\epsilon>0$ and large $p$, we have $m(H_n)=n^{o(1)}$ and hence $\liminf_{n\to\infty}\srank(H_n)/\sqrt{n}\ge 4$.
\end{enumerate}
\end{corollary}

In the complementary finite-$n$ regime, we establish a perturbation-free discrete Forster bound, certify finite Cochrane crossovers, and benchmark a standalone biquadratic/Knuth SAT separation oracle on $S_{16}$.

\begin{theorem}[Finite-Size Discrete Forster Bound, Certified Crossovers, and $S_{16}$ Oracle]
\label{thm:finite-regime}
Define $F(s):=\lfloor s\rfloor+\sqrt{\{s\}}$ for $s\ge 0$, where $\{s\}:=s-\lfloor s\rfloor\in[0,1)$.
\begin{enumerate}[label=(\roman*),leftmargin=2em,itemsep=2pt]
  \item \textbf{Sharper Discrete Forster Bound:} For every zero-free matrix $A\in\{\pm 1\}^{n\times n}$ ($n\ge 1$),
  \begin{equation}
    F\!\left(\frac{n}{\srank(A)}\right) \;\le\; \|A\|_{\mathrm{op}},
    \label{eq:discrete-forster-zf}
  \end{equation}
  and for every zero-diagonal tournament or conference matrix $S\in\{0,\pm 1\}^{n\times n}$ ($n\ge 2$, $S_{ii}=0$, $S_{ij}\in\{\pm 1\}$ for $i\ne j$),
  \begin{equation}
    F\!\left(\frac{n}{\srank_{\pm,0}(S)}\right) \;\le\; \|S\|_{\mathrm{op}};
    \label{eq:discrete-forster-zd}
  \end{equation}
  when $S$ is skew-symmetric, monotonicity of $F$ and $\srank_\wedge(S)\ge\srank_{\pm,0}(S)$ yield the same bound with $\srank_\wedge(S)$ in place of $\srank_{\pm,0}(S)$. While~\eqref{eq:discrete-forster-zf} never exceeds $\lceil\sqrt{n}\rceil$ on Hadamard matrices ($\|H_n\|_{\mathrm{op}}=\sqrt{n}$), for zero-diagonal skew-conference matrices ($\|S_n\|_{\mathrm{op}}=\sqrt{n-1}$)~\eqref{eq:discrete-forster-zd} improves the formal classical Forster threshold $n\ge k^2$ to $n\ge k(k-1)+r$ for every integer $r>k\bigl(1-(k-1)^{-1/2}\bigr)^2$, strictly lowering the first admissible order $4\mid n$ for every even $k\ge 6$; in particular,
  \[
    \srank_{\pm,0}(\mathrm{Paley}(32))\ge 7, \qquad \srank_\wedge(\mathrm{Paley}(32))\ge 8, \qquad \srank_\wedge(\mathrm{Paley}(60))\ge 10.
  \]
  \item \textbf{Certified Sufficient Crossovers:} Using Cochrane's explicit $C=10$, certified sufficient cutoffs for $\srank(H_{p+1})\ge c\sqrt{p+1}$ are $\log_{10} n_0\le 10{,}916$ at $c=1.01$ and $\log_{10} n_0\le 18{,}478{,}127$ at $c=1.50$ via Theorem~\ref{thm:2x-forster}, and $\log_{10} n_0\le 40{,}902{,}408{,}778$ at $c=2.05$ and $\log_{10} n_0\le 900{,}778{,}117{,}034$ at $c=2.20$ via the finite Gaussian certificate of Section~\ref{sec:crossovers}.
  \item \textbf{$S_{16}$ Biquadratic and Knuth SAT Separation Benchmark:} On a densest $12$-vertex core $W_{12}$ of the order-$16$ doubled Paley skew-conference matrix $S_{16}$ (projected symmetry group order~$12$), the standalone $10$-round CEGAR benchmark under the orientation assumption $\eta_0=+1$ refutes every encountered spurious rank-$6$ oriented-matroid SAT model over every nontrivial totally ordered integral domain: in pure $\mathrm{GP}_6$ mode ($4{,}608$ symmetry-expanded cuts, exact model-$1$ directed girth~$6$), and in combined $\mathrm{GP}_6+$Knuth mode ($4{,}800$ symmetry-expanded cuts, exact model-$1$ directed girth~$4$, discovering both length-$3$ and length-$4$ Knuth certificates across the $10$ rounds). All $4{,}608+4{,}800$ expanded clauses pass soundness verification on a perturbed exact rank-$6$ witness of $S_{16}[:15,:15]$, while the final post-cut formula remains satisfiable.
\end{enumerate}
\end{theorem}

\section{Preliminaries: Isotropic Balancing and Margin Complexity}
\label{sec:prelim}

Throughout, $\|\cdot\|_2$ denotes the Euclidean norm on $\mathbb{R}^d$, $S^{d-1}:=\{x\in\mathbb{R}^d:\|x\|_2=1\}$, $B^d:=\{x\in\mathbb{R}^d:\|x\|_2\le 1\}$, and $\|M\|_{\mathrm{op}}$ and $\|M\|_F$ denote the operator and Frobenius norms.

\begin{lemma}[Isotropic Balancing~\cite{Barthe1998,Forster2002}]
\label{lem:barthe}
Let $u_1,\dots,u_m\in\mathbb{R}^r\setminus\{0\}$ ($m\ge r\ge 1$) satisfy the strict subspace-density condition
\begin{equation}
  \bigl|\{i\in[m] : u_i\in W\}\bigr| \;<\; \frac{\dim W}{r}\,m
  \qquad\text{for every proper nonzero subspace } W\subsetneq\mathbb{R}^r.
  \label{eq:barthe-cond}
\end{equation}
Then there exists $T\in\mathrm{GL}_r(\mathbb{R})$ such that the unit vectors $\tilde u_i:=Tu_i/\|Tu_i\|_2\in S^{r-1}$ satisfy
\begin{equation}
  \sum_{i=1}^m \tilde u_i\tilde u_i^\top \;=\; \frac{m}{r}\,I_r.
  \label{eq:isotropy}
\end{equation}
In particular,~\eqref{eq:barthe-cond} holds automatically whenever $u_1,\dots,u_m$ are in general linear position and $m>r$; when $m=r$, any basis maps to an orthonormal basis, also satisfying~\eqref{eq:isotropy}.
\end{lemma}

Forster~\cite{Forster2002} and Barthe~\cite{Barthe1998} established isotropic balancing independently (Barthe via the reverse Brascamp--Lieb inequality under the full condition~\eqref{eq:barthe-cond}, Forster via a direct iterative argument in general position; see~\cite{HHPTZ2022} for historical remarks).

\begin{lemma}[Open-Sign Realizations and Spectral $L^1$/$L^2$ Identities]
\label{lem:isotropic-setup}
Let $A\in\{-1,0,+1\}^{n\times n}$ be nonzero with zero set $Z=Z(A)$, and let $d:=\srank_{\pm}^{\mathrm{free}}(A)\in\{1,\dots,n\}$. Then there exist unit vectors $u_1,\dots,u_n,v_1,\dots,v_n\in S^{d-1}$ such that:
\begin{enumerate}[label=(\roman*),leftmargin=2em,itemsep=1pt]
  \item $A_{ij}\langle u_i,v_j\rangle > 0$ for all $(i,j)\notin Z$;
  \item $\sum_{i=1}^n u_i u_i^\top = \frac{n}{d}I_d$;
  \item setting $z_{ij}:=|\langle u_i,v_j\rangle|\in[0,1]$, one has
  \begin{equation}
    \sum_{i,j=1}^n z_{ij}^2 \;=\; \frac{n^2}{d},
    \qquad
    \sum_{(i,j)\notin Z} z_{ij}^2 \;\ge\; \frac{n^2}{d}-|Z|,
    \qquad
    \sum_{(i,j)\notin Z} z_{ij} \;\le\; n\|A\|_{\mathrm{op}}.
    \label{eq:l1-l2-basic}
  \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
Since $A\ne 0$ and $A$ itself has rank at most $n$, we have $1\le d\le n$. Choose vectors $u_1^{(0)},\dots,u_n^{(0)}$ and $v_1^{(0)},\dots,v_n^{(0)}$ in $\mathbb{R}^d$ realizing $A$ on $[n]^2\setminus Z$. If any row $i$ (or column $j$) is entirely contained in $Z$ and has $u_i^{(0)}=0$ (or $v_j^{(0)}=0$), replace it by an arbitrary nonzero vector in $\mathbb{R}^d$ without affecting any entry outside $Z$. Because $[n]^2\setminus Z$ is finite and every $A_{ij}\langle u_i^{(0)},v_j^{(0)}\rangle$ ($(i,j)\notin Z$) is strictly positive, a sufficiently small perturbation places $u_1^{(0)},\dots,u_n^{(0)}$ in general linear position in $\mathbb{R}^d$ while preserving all strict sign inequalities off~$Z$. Applying Lemma~\ref{lem:barthe} yields $T\in\mathrm{GL}_d(\mathbb{R})$ such that $u_i:=Tu_i^{(0)}/\|Tu_i^{(0)}\|_2\in S^{d-1}$ satisfies~(ii). Setting $v_j:=T^{-\top}v_j^{(0)}/\|T^{-\top}v_j^{(0)}\|_2\in S^{d-1}$ preserves all signs because $\langle u_i,v_j\rangle$ is a positive scalar multiple of $\langle u_i^{(0)},v_j^{(0)}\rangle$ (namely $\langle Tu_i^{(0)},T^{-\top}v_j^{(0)}\rangle=\langle u_i^{(0)},v_j^{(0)}\rangle$), establishing~(i).

For~(iii), summing $z_{ij}^2 = v_j^\top(u_i u_i^\top)v_j$ over $i,j$ gives $\sum_{i,j}z_{ij}^2=\sum_j \frac{n}{d}\|v_j\|_2^2=\frac{n^2}{d}$, and subtracting $\sum_{(i,j)\in Z}z_{ij}^2\le |Z|$ gives the second inequality. Finally, letting $U\in\mathbb{R}^{n\times d}$ have rows $u_i^\top$, since $A_{ij}\langle u_i,v_j\rangle=z_{ij}$ for $(i,j)\notin Z$ and $A_{ij}=0$ for $(i,j)\in Z$, Cauchy--Schwarz and $\|u_i\|_2=\|v_j\|_2=1$ yield
\begin{align*}
  \sum_{(i,j)\notin Z} z_{ij}
  &\;=\; \sum_{j=1}^n \left\langle \sum_{i=1}^n A_{ij} u_i,\; v_j\right\rangle
  \;\le\; \sqrt{n}\left(\sum_{j=1}^n\left\|\sum_{i=1}^n A_{ij}u_i\right\|_2^2\right)^{1/2} \\
  &\;=\; \sqrt{n}\,\|A^\top U\|_F
  \;\le\; \sqrt{n}\,\|A\|_{\mathrm{op}}\|U\|_F
  \;=\; n\|A\|_{\mathrm{op}},
\end{align*}
using $\|A^\top U\|_F^2=\sum_{a=1}^d\|A^\top(Ue_a)\|_2^2\le \|A\|_{\mathrm{op}}^2\|U\|_F^2 = n\|A\|_{\mathrm{op}}^2$.
\end{proof}

From~\eqref{eq:l1-l2-basic} and $z_{ij}^2\le z_{ij}$, the ratio $K:=n/d$ always obeys classical Forster's upper bound
\begin{equation}
  K \;=\; \frac{n}{d} \;\le\; \|A\|_{\mathrm{op}} + \frac{|Z|}{n}.
  \label{eq:forster-K-upper}
\end{equation}
For margin complexity~\eqref{eq:mc-def} on any $n\times n$ Hadamard matrix $H_n$: taking $u_i=e_i, v_j=(H_n)_{:,j}/\sqrt{n}\in S^{n-1}$ achieves $H_{ij}\langle u_i,v_j\rangle=1/\sqrt{n}$, so $\mc(H_n)\le\sqrt{n}$. Conversely, for any realization with $\|u_i\|_2,\|v_j\|_2\le 1$ and $\min_{i,j}H_{ij}\langle u_i,v_j\rangle=\mu>0$, the Frobenius Cauchy--Schwarz step above gives $n^2\mu\le \sum_{i,j}H_{ij}\langle u_i,v_j\rangle\le n\|H_n\|_{\mathrm{op}}=n^{3/2}$, so $\mu\le 1/\sqrt{n}$ and hence $\mc(H_n)=\sqrt{n}$~\cite{LMSS2007}.

\section{Shared Geometric Backbone: Heavy Entries, Triple Counting, and Spectral Nets}
\label{sec:backbone}

Both Theorem~\ref{thm:2x-forster} and Theorem~\ref{thm:gaussian-refinement} build on the same three-stage geometric extraction, valid at \emph{any} threshold $t\in(0,1)$ and using row isotropy alone (without column isotropy). Let $A\in\{-1,0,+1\}^{n\times n}$ be nonzero with $|Z|\le n$ and $d=\srank_{\pm}^{\mathrm{free}}(A)$, let $u_i,v_j\in S^{d-1}$ be given by Lemma~\ref{lem:isotropic-setup}, put $K:=n/d$, and define
\[
  E \;:=\; \bigl\{(i,j)\in[n]^2\setminus Z : z_{ij} > t\bigr\},
  \qquad
  N_j \;:=\; \{i\in[n] : (i,j)\in E\}.
\]

\begin{lemma}[Step 0: Heavy-Entry Forcing from $L^2/L^1$ Deficit]
\label{lem:step0}
Let $t\in(0,1)$ and $\varepsilon\in(0,1)$. Suppose $d<\frac{1-\varepsilon}{t}\frac{n}{\|A\|_{\mathrm{op}}}$, and if $Z\ne\emptyset$ assume further that $\|A\|_{\mathrm{op}}\ge \frac{2}{\varepsilon t}$. Then
\begin{equation}
  K \;>\; \frac{t}{1-\varepsilon}\|A\|_{\mathrm{op}},
  \qquad
  |E| \;>\; \gamma\, n K,
  \qquad
  \gamma \;:=\; \frac{\kappa\varepsilon t}{(1-\varepsilon)(1-t)},
  \label{eq:step0-bounds}
\end{equation}
where $\kappa=1$ if $Z=\emptyset$ and $\kappa=\frac{1}{3}$ if $Z\ne\emptyset$.
\end{lemma}

\begin{proof}
The first inequality is immediate from $K=n/d$. For every $z\in[0,1]$, $z^2-tz=z(z-t)\le (1-t)\mathbf{1}_{\{z>t\}}$. Summing over all $(i,j)\notin Z$ and applying~\eqref{eq:l1-l2-basic} gives
\[
  \frac{n^2}{d} - |Z| \;\le\; \sum_{(i,j)\notin Z} z_{ij}^2 \;\le\; t\sum_{(i,j)\notin Z} z_{ij} + (1-t)|E| \;\le\; t n\|A\|_{\mathrm{op}} + (1-t)|E|.
\]
Since $n^2/d > \frac{t}{1-\varepsilon}n\|A\|_{\mathrm{op}}$, rearranging yields $(1-t)|E| > \frac{\varepsilon t}{1-\varepsilon}n\|A\|_{\mathrm{op}} - |Z|$. When $Z=\emptyset$, $|Z|=0$ and~\eqref{eq:forster-K-upper} gives $\|A\|_{\mathrm{op}}\ge K$, yielding $|E|>\frac{\varepsilon t}{(1-\varepsilon)(1-t)}nK$. When $Z\ne\emptyset$, $|Z|\le n$ and $\|A\|_{\mathrm{op}}\ge \frac{2}{\varepsilon t}>2$ imply both $|Z|\le \frac{\varepsilon t}{2}n\|A\|_{\mathrm{op}}\le \frac{\varepsilon t}{2(1-\varepsilon)}n\|A\|_{\mathrm{op}}$ and $K\le \|A\|_{\mathrm{op}}+1\le \frac{3}{2}\|A\|_{\mathrm{op}}$, hence $\|A\|_{\mathrm{op}}\ge \frac{2}{3}K$ and $(1-t)|E|>\frac{\varepsilon t}{2(1-\varepsilon)}n\|A\|_{\mathrm{op}}\ge \frac{\varepsilon t}{3(1-\varepsilon)}nK$.
\end{proof}

\begin{lemma}[Step 1: Triple Counting and Column Truncation without Column Isotropy]
\label{lem:step1}
Under the hypotheses of Lemma~\ref{lem:step0}, there exist subsets $I^*,\widetilde J^*\subseteq[n]$ such that:
\begin{enumerate}[label=(\roman*),leftmargin=2em,itemsep=1pt]
  \item $\frac{t^2\gamma}{6}K \le |I^*| < \frac{9}{4t^4}K$;
  \item $|\widetilde J^*| = \bigl\lceil\frac{t^4\gamma^2}{6}K\bigr\rceil$;
  \item for \emph{every} $j\in\widetilde J^*$, $|N_j\cap I^*|\ge \frac{t^2\gamma}{6}K \ge \rho|I^*|$, where $\rho:=\frac{2}{27}t^6\gamma$.
\end{enumerate}
\end{lemma}

\begin{proof}
For every column $j\in[n]$, we have $|N_j|<K/t^2$: if $N_j=\emptyset$ this holds trivially since $K>0$, while if $N_j\ne\emptyset$ then $u$-isotropy gives
\begin{equation}
  t^2|N_j| \;<\; \sum_{i\in N_j}\langle u_i,v_j\rangle^2 \;\le\; \sum_{i=1}^n\langle u_i,v_j\rangle^2 \;=\; K
  \quad\Longrightarrow\quad
  |N_j| \;<\; \frac{K}{t^2}.
  \label{eq:Nj-bound}
\end{equation}
Set $\theta_0:=\frac{2}{3}t^2$ (the unique interior maximizer of $(t^2-\theta_0)\theta_0^2$, improving the choice $\frac{1}{2}t^2$ by $\frac{32}{27}$), and define for each row $i\in[n]$ the similarity neighborhood
\[
  I_i \;:=\; \bigl\{i'\in[n] : |\langle u_i,u_{i'}\rangle| > \theta_0\bigr\}.
\]
Since $i\in I_i$ ($\theta_0<1$), $I_i$ is always nonempty, and $u$-isotropy with $\|u_i\|_2=1$ gives
\begin{equation}
  \theta_0^2|I_i| \;<\; \sum_{i'\in I_i}\langle u_i,u_{i'}\rangle^2 \;\le\; \sum_{i'=1}^n\langle u_i,u_{i'}\rangle^2 \;=\; K
  \quad\Longrightarrow\quad
  |I_i| \;<\; \frac{K}{\theta_0^2} \;=\; \frac{9}{4t^4}K.
  \label{eq:Ii-bound}
\end{equation}
For each fixed $j\in[n]$, write $\sigma_{ij}:=A_{ij}=\sgn(\langle u_i,v_j\rangle)$ for $i\in N_j$. Since $\|v_j\|_2=1$ and $\sigma_{ij}\langle u_i,v_j\rangle=z_{ij}>t$,
\[
  \sum_{i,i'\in N_j} |\langle u_i,u_{i'}\rangle|
  \;\ge\; \sum_{i,i'\in N_j} \sigma_{ij}\sigma_{i'j}\langle u_i,u_{i'}\rangle
  \;=\; \left\|\sum_{i\in N_j}\sigma_{ij}u_i\right\|_2^2
  \;\ge\; \left(\sum_{i\in N_j} z_{ij}\right)^2
  \;\ge\; t^2|N_j|^2,
\]
strictly whenever $N_j\ne\emptyset$. Splitting the double sum according to whether $i'\in I_i$ ($|\langle u_i,u_{i'}\rangle|\le 1$) or $i'\notin I_i$ ($|\langle u_i,u_{i'}\rangle|\le\theta_0$) yields
\[
  \sum_{i\in N_j}|N_j\cap I_i| \;\ge\; (t^2-\theta_0)|N_j|^2 \;=\; \frac{t^2}{3}|N_j|^2,
\]
strictly whenever $N_j\ne\emptyset$. Since $|E|>0$ by Lemma~\ref{lem:step0}, at least one $N_j$ is nonempty; summing over $j\in[n]$ and applying Cauchy--Schwarz gives
\[
  |T| \;:=\; \sum_{(i,j)\in E} |N_j\cap I_i| \;>\; \frac{t^2}{3}\sum_{j=1}^n |N_j|^2 \;\ge\; \frac{t^2}{3n}|E|^2.
\]
Define $G:=\bigl\{(i,j)\in E : |N_j\cap I_i|\ge \frac{t^2|E|}{6n}\bigr\}$. Using $|N_j\cap I_i|\le |N_j|<K/t^2$ from~\eqref{eq:Nj-bound} on $G$,
\[
  |T| \;=\; \sum_{(i,j)\in G}|N_j\cap I_i| + \sum_{(i,j)\in E\setminus G}|N_j\cap I_i|
  \;\le\; |G|\frac{K}{t^2} + |E|\frac{t^2|E|}{6n}
  \;<\; |G|\frac{K}{t^2} + \frac{1}{2}|T|.
\]
Hence $|G|\frac{K}{t^2}>\frac{1}{2}|T|>\frac{t^2}{6n}|E|^2$, and substituting $|E|>\gamma nK$ yields $|G|>\frac{t^4\gamma^2}{6}nK$. Averaging $|\{j\in[n]:(i,j)\in G\}|$ over $i\in[n]$ yields a row $i^*\in[n]$ whose column set $J^*:=\{j\in[n]:(i^*,j)\in G\}$ satisfies $|J^*|>\frac{t^4\gamma^2}{6}K$.

Set $I^*:=I_{i^*}$, and truncate $J^*$ to an arbitrary subset $\widetilde J^*\subseteq J^*$ of exact size $\lceil\frac{t^4\gamma^2}{6}K\rceil$ (valid since $|J^*|$ is an integer strictly exceeding $\frac{t^4\gamma^2}{6}K$). Every $j\in\widetilde J^*$ satisfies $(i^*,j)\in G$, so $|N_j\cap I^*|\ge \frac{t^2|E|}{6n}>\frac{t^2\gamma}{6}K$. Combining with~\eqref{eq:Ii-bound} establishes $|I^*|\ge |N_j\cap I^*|\ge \frac{t^2\gamma}{6}K$ and $|N_j\cap I^*|/|I^*|\ge \frac{t^2\gamma/6}{9/(4t^4)}=\frac{2}{27}t^6\gamma=\rho$.
\end{proof}

\begin{lemma}[Step 2--3: Top-$L$ Covariance Projection and One-Sided Voronoi Net]
\label{lem:step23}
Let $I^*,\widetilde J^*,\rho$ be given by Lemma~\ref{lem:step1}, and fix any $\eta\in(0,t/2)$. Set $L:=\lceil\frac{2}{\eta^2\rho}\rceil$ and $N:=\bigl(1+\frac{4}{\eta}\bigr)^L$. Then there exist an orthogonal projection $P:\mathbb{R}^d\to\mathbb{R}^d$ of rank at most $L$ (with complement $Q:=I_d-P$), a sign $\sigma\in\{\pm 1\}$, subsets $R_0\subseteq I^*$ and $J_s\subseteq\widetilde J^*$, and a set of pairs $\mathcal{P}_0\subseteq (R_0\times J_s)\setminus Z$ such that:
\begin{enumerate}[label=(\roman*),leftmargin=2em,itemsep=1pt]
  \item $|\mathcal{P}_0|\ge \frac{\rho}{4N}|I^*|\,|\widetilde J^*|$ (in particular $|R_0|\ge \frac{\rho}{4N}|I^*|$ and $|J_s|\ge \frac{\rho}{4N}|\widetilde J^*|$);
  \item every $(i,j)\in\mathcal{P}_0$ satisfies $\sigma\langle u_i,v_j\rangle > t$ and $|\langle Q u_i, Q v_j\rangle|<\eta$;
  \item \emph{every} $(i,j)\in R_0\times J_s$ (including pairs outside $\mathcal{P}_0$) satisfies $\sigma\langle Pu_i, Pv_j\rangle > t-2\eta$.
\end{enumerate}
\end{lemma}

\begin{proof}
The covariance matrix $\Sigma:=\frac{1}{|I^*|}\sum_{i\in I^*} u_i u_i^\top\succeq 0$ has $\Tr(\Sigma)=1$. Let $\lambda_1\ge\cdots\ge\lambda_d\ge 0$ be its eigenvalues with orthonormal eigenvectors $e_1,\dots,e_d$, and let $P$ be the orthogonal projection onto $\operatorname{span}(e_1,\dots,e_{\min(L,d)})$ and $Q:=I_d-P$. Whether $L\ge d$ ($Q=0$) or $L<d$ ($\lambda_{L+1}\le\frac{1}{L+1}<\frac{1}{L}$), we have $\|Q\Sigma Q\|_{\mathrm{op}}<\frac{1}{L}$. Thus for every $j\in\widetilde J^*$,
\[
  \frac{1}{|I^*|}\sum_{i\in I^*}\langle Q u_i, Q v_j\rangle^2
  \;=\; v_j^\top(Q\Sigma Q)v_j
  \;\le\; \|Q\Sigma Q\|_{\mathrm{op}}\|v_j\|_2^2
  \;<\; \frac{1}{L}.
\]
By Markov's inequality, $B_j:=\{i\in I^* : |\langle Qu_i, Qv_j\rangle|\ge\eta\}$ satisfies $|B_j|\le \frac{1}{\eta^2 L}|I^*|\le \frac{\rho}{2}|I^*|\le \frac{1}{2}|N_j\cap I^*|$, so $A_j':=(N_j\cap I^*)\setminus B_j$ has $|A_j'|\ge \frac{\rho}{2}|I^*|$ for every $j\in\widetilde J^*$.

Set $\mathcal{P}:=\{(i,j):j\in\widetilde J^*,\,i\in A_j'\}\subseteq(I^*\times\widetilde J^*)\setminus Z$, so $|\mathcal{P}|\ge \frac{\rho}{2}|I^*|\,|\widetilde J^*|$. Splitting $\mathcal{P}=\mathcal{P}_+\sqcup\mathcal{P}_-$ by $\sgn(\langle u_i,v_j\rangle)=A_{ij}\in\{\pm 1\}$ and picking the majority sign $\sigma\in\{\pm 1\}$ gives $|\mathcal{P}_\sigma|\ge \frac{\rho}{4}|I^*|\,|\widetilde J^*|$, with $\sigma\langle Pu_i,Pv_j\rangle=\sigma\langle u_i,v_j\rangle-\sigma\langle Qu_i,Qv_j\rangle>t-\eta$ on all of $\mathcal{P}_\sigma$.

Take a maximal $\frac{\eta}{2}$-separated subset $\{c_1,\dots,c_M\}$ of the unit ball $B(\Ran P)$. The disjoint open balls of radius $\frac{\eta}{4}$ centered at $c_1,\dots,c_M$ lie in $(1+\frac{\eta}{4})B(\Ran P)$, so volume comparison gives $M\le(1+4/\eta)^{\rank P}\le N$. Partition $\widetilde J^*=\bigsqcup_{s=1}^M J_s$ by nearest net point, so $\diam(\{Pv_j:j\in J_s\})\le\eta$ for each~$s$. Picking $s\in[M]$ maximizing $|\mathcal{P}_\sigma\cap(I^*\times J_s)|$ yields $|\mathcal{P}_\sigma\cap(I^*\times J_s)|\ge \frac{\rho}{4N}|I^*|\,|\widetilde J^*|$. Define
\[
  R_0 \;:=\; \bigl\{i\in I^* : \exists\,j'\in J_s \text{ with }(i,j')\in\mathcal{P}_\sigma\bigr\},
  \qquad
  \mathcal{P}_0 \;:=\; \mathcal{P}_\sigma\cap(R_0\times J_s) \;=\; \mathcal{P}_\sigma\cap(I^*\times J_s).
\]
Then~(i) and~(ii) hold immediately. For~(iii), given any $i\in R_0$ and $j\in J_s$, pick a witness $j'\in J_s$ with $(i,j')\in\mathcal{P}_\sigma$; since $\|Pu_i\|_2\le 1$ and $\|Pv_j-Pv_{j'}\|_2\le\eta$,
\[
  \sigma\langle Pu_i,Pv_j\rangle
  \;=\; \sigma\langle Pu_i,Pv_{j'}\rangle + \sigma\langle Pu_i, Pv_j-Pv_{j'}\rangle
  \;>\; (t-\eta) - \eta \;=\; t-2\eta.\qedhere
\]
\end{proof}

\section{Proof of Theorem~\ref{thm:2x-forster}: The \texorpdfstring{$2\times$}{2x} Forster Geometric Lemma}
\label{sec:proof-2x}

\begin{proof}[Proof of Theorem~\ref{thm:2x-forster}]
Suppose $d=\srank_{\pm}^{\mathrm{free}}(A)<\frac{1-\varepsilon}{t}\frac{n}{\|A\|_{\mathrm{op}}}$. Since $A\ne 0$ has rank at most $n$, we have $1\le d\le n$, so Lemmas~\ref{lem:isotropic-setup},~\ref{lem:step0},~\ref{lem:step1}, and~\ref{lem:step23} apply with $\eta:=\frac{t-1/2}{2}\in(0,\frac{1}{4})$, producing $P,Q,\sigma,R_0,J_s$.

Take any $i\in R_0$ and any $j\in J_s$. By Lemma~\ref{lem:step23}(iii), $\sigma\langle Pu_i,Pv_j\rangle>t-2\eta=\frac{1}{2}$. Put $a:=\|Pu_i\|_2\in[0,1]$ and $c:=\|Pv_j\|_2\in[0,1]$, so $ac\ge\sigma\langle Pu_i,Pv_j\rangle>\frac{1}{2}$, $\|Qu_i\|_2=\sqrt{1-a^2}$, and $\|Qv_j\|_2=\sqrt{1-c^2}$. By the exact quadratic identity
\begin{equation}
  (1-ac)^2 - (1-a^2)(1-c^2) \;=\; (a-c)^2 \;\ge\; 0
  \label{eq:exact-ac-identity}
\end{equation}
and $1-ac\ge 0$, we obtain $\sqrt{1-a^2}\sqrt{1-c^2}\le 1-ac\le 1-\sigma\langle Pu_i,Pv_j\rangle$. Therefore
\begin{align*}
  \sigma\langle u_i,v_j\rangle
  &\;=\; \sigma\langle Pu_i,Pv_j\rangle + \sigma\langle Qu_i,Qv_j\rangle
  \;\ge\; \sigma\langle Pu_i,Pv_j\rangle - \sqrt{1-a^2}\sqrt{1-c^2} \\
  &\;\ge\; 2\sigma\langle Pu_i,Pv_j\rangle - 1
  \;>\; 0.
\end{align*}
Thus $A_{ij}=\sigma$ on all of $(R_0\times J_s)\setminus Z$. By Lemmas~\ref{lem:step0},~\ref{lem:step1}, and~\ref{lem:step23}(i),
\[
  m_Z(A) \;\ge\; \min(|R_0|,|J_s|) \;\ge\; \frac{\rho}{4N}\min(|I^*|,|\widetilde J^*|)
  \;\ge\; \frac{\rho}{4N}\min\!\left(\frac{t^2\gamma}{6},\,\frac{t^4\gamma^2}{6}\right)\frac{t}{1-\varepsilon}\|A\|_{\mathrm{op}},
\]
proving~\eqref{eq:thm1-quant}.

For~\eqref{eq:thm1-asymp}, fix $\delta\in(0,\frac{1}{8})$ and set $t=\frac{1}{2}+\delta$, $\varepsilon=\delta$ (so $\frac{1-\varepsilon}{t}=2-\frac{6\delta}{1+2\delta}$). Replacing $\kappa$ by its lower value $\frac{1}{3}$ makes all parameters $(\gamma,\rho,L,N)$ depend solely on $\delta$, so~\eqref{eq:thm1-quant} contradicts $m_{Z(A_n)}(A_n)=o(\|A_n\|_{\mathrm{op}})$ for all sufficiently large $n$.

For the rate~\eqref{eq:thm1-rate}, with $t=\frac{1}{2}+\delta$ and $\varepsilon=\delta\in(0,\frac{1}{8})$ we have $\eta=\frac{\delta}{2}$, $\gamma=\Theta(\delta)$, $\rho=\Theta(\delta)$, $L=\Theta(\delta^{-3})$, and $\log N=O(\delta^{-3}\log(1/\delta))$ uniformly across both $Z=\emptyset$ and $Z\ne\emptyset$. Thus~\eqref{eq:thm1-quant} forces $m_Z(A)\ge \exp\bigl(-C_1\delta^{-3}\log(1/\delta)\bigr)\|A\|_{\mathrm{op}}$ for an absolute $C_1>0$. Comparing with $m_Z(A)\le C\|A\|_{\mathrm{op}}^{1-\delta_0}$ yields a contradiction at $\delta=C_2(\delta_0)\bigl(\frac{\log\log\|A\|_{\mathrm{op}}}{\log\|A\|_{\mathrm{op}}}\bigr)^{1/3}$ for large $\|A\|_{\mathrm{op}}$, proving~\eqref{eq:thm1-rate}.
\end{proof}

\begin{proposition}[Sharpness of the Pointwise Projection Inequality at $t=\frac{1}{2}$]
\label{prop:t-half-sharp}
For every $t\in(0,\frac{1}{2})$ and every $m\times m$ sign matrix $H\in\{\pm 1\}^{m\times m}$ admitting a sign realization $H=\sgn(\widetilde U\widetilde V^\top)$ with $\widetilde u_i,\widetilde v_j\in S^{r-1}$, there exist unit vectors $u_1,\dots,u_m,v_1,\dots,v_m\in S^{r+1}$ and a rank-$1$ orthogonal projection $P$ such that $\langle Pu_i,Pv_j\rangle = t$ for all $i,j\in[m]$ while $\sgn(\langle u_i,v_j\rangle)=H_{ij}$ identically.
\end{proposition}

\begin{proof}
Set $u_i:=\bigl(\sqrt{t},\,\sqrt{t},\,\sqrt{1-2t}\,\widetilde u_i\bigr)\in S^{r+1}$, $v_j:=\bigl(\sqrt{t},\,-\sqrt{t},\,\sqrt{1-2t}\,\widetilde v_j\bigr)\in S^{r+1}$, and let $P$ project onto the first coordinate. Then $\|u_i\|_2=\|v_j\|_2=1$, $\langle Pu_i,Pv_j\rangle=t$, and $\langle u_i,v_j\rangle=(1-2t)\langle\widetilde u_i,\widetilde v_j\rangle$ has exact sign $H_{ij}$ (verified at $t=0.49$ on $H_8=I_8+S_8$).
\end{proof}

Note that at the boundary $\sigma\langle Pu_i,Pv_j\rangle=\frac{1}{2}$, the inequality $2\sigma\langle Pu_i,Pv_j\rangle-1\ge 0$ already forces $\sigma\langle u_i,v_j\rangle>0$ on off-zero entries because $\langle u_i,v_j\rangle\ne 0$ there; Proposition~\ref{prop:t-half-sharp} shows that the pointwise projection inequality itself cannot cross below $\frac{1}{2}$ without invoking additional structure from the orthogonal residual.

\section{Proof of Theorem~\ref{thm:gaussian-refinement}: High-Threshold Gaussian Halfspace Rounding}
\label{sec:proof-gaussian}

When $t<\frac{1}{2}$, any sign flip $\langle u_i,v_j\rangle<0$ on $R_0\times J_s$ forces the normalized residual vectors $\hat q_i:=Qu_i/\|Qu_i\|_2$ and $\hat r_j:=Qv_j/\|Qv_j\|_2$ to be strongly anticorrelated ($\langle\hat q_i,\hat r_j\rangle<-\frac{t_1}{1-t_1}$), whereas after separating out rows and columns of small residual norm, every surviving good pair $(i,j)\in\mathcal{P}_1$ has nearly orthogonal normalized residuals ($|\langle\hat q_i,\hat r_j\rangle|<\eta_1$). A single high-threshold Gaussian halfspace cut $g\sim\mathcal{N}(0,I_Q)$ separates these two regimes exponentially in $\tau^2$. We first establish completely elementary bivariate Gaussian tail bounds (denoting standard normal variables by $X,Y,W,\xi$ to avoid any confusion with the zero set $Z$).

\begin{lemma}[Elementary Bivariate Gaussian Tail Bounds]
\label{lem:gauss-tails}
Let $g\sim\mathcal{N}(0,I_r)$ be a standard Gaussian vector in $\mathbb{R}^r$, let $\hat q,\hat r\in S^{r-1}$ have correlation $\rho:=\langle\hat q,\hat r\rangle$, and let $\tau\ge 1$. Put $c_0:=\frac{e^{-2}}{8\pi}$.
\begin{enumerate}[label=(\roman*),leftmargin=2em,itemsep=2pt]
  \item \textbf{Single-vector upper bound:} $\Pr[\langle\hat q,g\rangle>\tau]\le \frac{1}{\tau\sqrt{2\pi}}e^{-\tau^2/2}$.
  \item \textbf{Anticorrelated pair upper bound:} If $\rho\le -\beta$ for some $\beta\in(0,1)$, then
  \begin{equation}
    \Pr\bigl[\langle\hat q,g\rangle>\tau \text{ and } \langle\hat r,g\rangle>\tau\bigr]
    \;\le\; \frac{\sqrt{1-\beta}}{2\sqrt{\pi}\,\tau}\exp\!\left(-\frac{\tau^2}{1-\beta}\right).
    \label{eq:gauss-ub}
  \end{equation}
  \item \textbf{Near-orthogonal pair lower bound:} If $|\rho|\le \eta_1$ for some $\eta_1\in(0,\frac{1}{4}]$, then
  \begin{equation}
    \Pr\bigl[\langle\hat q,g\rangle>\tau \text{ and } \langle\hat r,g\rangle>\tau\bigr]
    \;\ge\; \frac{c_0}{\tau^2}\exp\!\left(-\frac{\tau^2}{1-\eta_1}\right).
    \label{eq:gauss-lb}
  \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
For~(i), $X:=\langle\hat q,g\rangle\sim\mathcal{N}(0,1)$, and $\int_\tau^\infty e^{-x^2/2}\,dx\le \int_\tau^\infty\frac{x}{\tau}e^{-x^2/2}\,dx=\frac{1}{\tau}e^{-\tau^2/2}$.

For~(ii), if $\rho=-1$ then $\hat q+\hat r=0$, so the joint event is impossible (probability~$0$). If $-1<\rho\le -\beta$, then $W:=\langle\hat q+\hat r,g\rangle/\sqrt{2(1+\rho)}\sim\mathcal{N}(0,1)$ and the joint event implies $W>\sqrt{2}\tau/\sqrt{1+\rho}$. Applying~(i) and noting that $s\mapsto \sqrt{s}\,e^{-\tau^2/s}$ is increasing on $(0,\infty)$ gives
\[
  \Pr\bigl[\langle\hat q,g\rangle>\tau,\;\langle\hat r,g\rangle>\tau\bigr]
  \;\le\; \frac{\sqrt{1+\rho}}{2\sqrt{\pi}\,\tau}\exp\!\left(-\frac{\tau^2}{1+\rho}\right)
  \;\le\; \frac{\sqrt{1-\beta}}{2\sqrt{\pi}\,\tau}\exp\!\left(-\frac{\tau^2}{1-\beta}\right).
\]

For~(iii), write $X:=\langle\hat q,g\rangle$ and $Y:=\langle\hat r,g\rangle=\rho X+\sqrt{1-\rho^2}\,\xi$ with $\xi\sim\mathcal{N}(0,1)$ independent of $X$. Set $u:=\frac{(1+\eta_1)\tau+\eta_1\tau^{-1}}{\sqrt{1-\eta_1^2}}\ge\tau\ge 1$. Whenever $X\in(\tau,\tau+\tau^{-1})$ and $\xi>u$, since $|\rho|\le\eta_1$ implies $\rho X\ge -\eta_1(\tau+\tau^{-1})$ and $\sqrt{1-\rho^2}\ge\sqrt{1-\eta_1^2}$, we obtain $Y>-\eta_1(\tau+\tau^{-1})+(1+\eta_1)\tau+\eta_1\tau^{-1}=\tau$. By independence, $\Pr[X>\tau,\,Y>\tau]\ge\Pr[X\in(\tau,\tau+\tau^{-1})]\Pr[\xi>u]$. For $\tau\ge 1$, $(\tau+\tau^{-1})^2\le \tau^2+3$, so
\[
  \Pr\bigl[X\in(\tau,\tau+\tau^{-1})\bigr] \;\ge\; \frac{e^{-3/2}}{\tau\sqrt{2\pi}}e^{-\tau^2/2}.
\]
The Mills ratio lower bound $\Pr[\xi>u]\ge \frac{u}{u^2+1}\frac{1}{\sqrt{2\pi}}e^{-u^2/2}\ge \frac{1}{2u\sqrt{2\pi}}e^{-u^2/2}$ (since $\frac{d}{du}\bigl(\frac{u}{u^2+1}e^{-u^2/2}\bigr)=-\frac{u^4+2u^2-1}{(u^2+1)^2}e^{-u^2/2}\ge -e^{-u^2/2}$ and $u\ge 1$), together with $u\le\frac{\frac{5}{4}\tau+\frac{1}{4}\tau}{\sqrt{15/16}}<2\tau$ and
\[
  u^2 \;=\; \frac{(1+\eta_1)^2\tau^2 + 2\eta_1(1+\eta_1) + \eta_1^2\tau^{-2}}{1-\eta_1^2}
  \;\le\; \frac{1+\eta_1}{1-\eta_1}\tau^2 + \frac{11}{15}
  \;<\; \frac{1+\eta_1}{1-\eta_1}\tau^2 + 1
\]
for $\eta_1\in(0,\frac{1}{4}]$ and $\tau\ge 1$, yields $\Pr[\xi>u]\ge \frac{e^{-1/2}}{4\tau\sqrt{2\pi}}\exp\!\bigl(-\frac{1+\eta_1}{2(1-\eta_1)}\tau^2\bigr)$. Multiplying the two bounds and using $\frac{1}{2}+\frac{1+\eta_1}{2(1-\eta_1)}=\frac{1}{1-\eta_1}$ proves~\eqref{eq:gauss-lb} with $c_0=\frac{e^{-2}}{8\pi}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:gaussian-refinement}]
Fix $\phi\in[0,1)$ and $C>0$, put $s:=t_*:=\frac{1}{4-2\phi}\in[\frac{1}{4},\frac{1}{2})$, and write $M_n:=\|A_n\|_{\mathrm{op}}\to\infty$. Set the universal constant $c:=\frac{1}{20}$, and let $\delta\in(0,\delta_{\max}(\phi))$ be a small parameter (chosen below as $\delta=D(\frac{\log\log M_n}{\log M_n})^{1/4}$), where $\delta_{\max}(\phi)>0$ is small enough that $t:=s+\delta<\frac{1}{2}$, $\eta:=c\delta$, $t_1:=t-2\eta=s+(1-2c)\delta\in(s,\frac{1}{2})$, $\beta:=\frac{t_1}{1-t_1}\in(0,1)$, and $\eta_1:=\frac{\eta}{t_1^2}\le \min(\frac{1}{4},\frac{\beta}{2})$. Put $\varepsilon:=\delta$, so $\frac{1-\varepsilon}{t}=4-2\phi-O_\phi(\delta)$. Suppose for contradiction that $d=\srank_{\pm}^{\mathrm{free}}(A_n)<\frac{1-\varepsilon}{t}\frac{n}{M_n}$.

For sufficiently large $M_n$ (so that $M_n\ge\frac{2}{\delta t}$ when $Z\ne\emptyset$), apply Lemmas~\ref{lem:isotropic-setup},~\ref{lem:step0},~\ref{lem:step1}, and~\ref{lem:step23} to obtain $P,Q,\sigma,R_0,J_s,\mathcal{P}_0$. Replacing $A_n$ by $\sigma A_n$ and $v_j$ by $\sigma v_j$, assume $\sigma=+1$. Note that uniformly in $\delta\in(0,\delta_{\max}(\phi))$ we have $\gamma=\Theta_\phi(\delta)$, $\rho=\Theta_\phi(\delta)$, $L=\lceil\frac{2}{\eta^2\rho}\rceil=\Theta_\phi(\delta^{-3})$, and $\log N=O_\phi(\delta^{-3}\log(1/\delta))$, while $\Omega_\phi(\delta M_n)\le |I^*|\le O_\phi(M_n)$ and $|\widetilde J^*|=\Theta_\phi(\delta^2 M_n + 1)$ (using $K=\Theta_\phi(M_n)$).

\parhead{Step 3b: Residual-norm dichotomization.}
Partition $R_0=R_0^{\mathrm{small}}\sqcup R_1$ and $J_s=J_s^{\mathrm{small}}\sqcup S_1$, where $R_0^{\mathrm{small}}:=\{i\in R_0 : \|Qu_i\|_2\le t_1\}$ and $J_s^{\mathrm{small}}:=\{j\in J_s : \|Qv_j\|_2\le t_1\}$. For every $i\in R_0^{\mathrm{small}}$ and $j\in J_s$, Lemma~\ref{lem:step23}(iii) gives $|\langle Qu_i,Qv_j\rangle|\le t_1<\langle Pu_i,Pv_j\rangle$, so $\langle u_i,v_j\rangle>0$ and $R_0^{\mathrm{small}}\times J_s$ is $+1$-monochromatic off~$Z$; symmetrically, so is $R_0\times J_s^{\mathrm{small}}$. If either $|\mathcal{P}_0\cap(R_0^{\mathrm{small}}\times J_s)|\ge\frac{1}{3}|\mathcal{P}_0|$ or $|\mathcal{P}_0\cap(R_0\times J_s^{\mathrm{small}})|\ge\frac{1}{3}|\mathcal{P}_0|$, then
\begin{equation}
  m_Z(A_n) \;\ge\; \frac{\rho}{12N}\min(|I^*|,|\widetilde J^*|) \;\ge\; c_\phi^{(1)}\,\frac{\delta^3 M_n}{N},
  \label{eq:small-escape-unif}
\end{equation}
which satisfies $\log m_Z(A_n)\ge \log M_n - O_\phi(\delta^{-3}\log(1/\delta)) - O_\phi(\log(1/\delta))$ uniformly in $\delta$. At $\delta=D(\frac{\log\log M_n}{\log M_n})^{1/4}$ this yields $\log m_Z(A_n)=(1-o(1))\log M_n>\phi\log M_n+\log C$ for large $M_n$, a contradiction.

Otherwise, $\mathcal{P}_1:=\mathcal{P}_0\cap(R_1\times S_1)$ satisfies
\begin{equation}
  |\mathcal{P}_1| \;\ge\; \frac{1}{3}|\mathcal{P}_0| \;\ge\; \frac{\rho}{12N}|I^*|\,|\widetilde J^*|.
  \label{eq:P1-size}
\end{equation}
In particular $R_1,S_1$ are nonempty ($\Ran Q\ne\{0\}$), and every $i\in R_1,j\in S_1$ has $\|Qu_i\|_2>t_1$, $\|Qv_j\|_2>t_1$, so the unit residual vectors $\hat q_i:=Qu_i/\|Qu_i\|_2$ and $\hat r_j:=Qv_j/\|Qv_j\|_2$ in $S(\Ran Q)$ are well-defined. Moreover:
\begin{itemize}[leftmargin=1.8em,itemsep=2pt]
  \item Every good pair $(i,j)\in\mathcal{P}_1$ satisfies $|\langle\hat q_i,\hat r_j\rangle|=\frac{|\langle Qu_i,Qv_j\rangle|}{\|Qu_i\|_2\|Qv_j\|_2}<\frac{\eta}{t_1^2}=\eta_1$.
  \item For every bad off-$Z$ pair $(i,j)\in H_-:=\{(i,j)\in(R_1\times S_1)\setminus Z : A_{ij}=-1\}$, we have $\langle u_i,v_j\rangle<0$ and $\langle Pu_i,Pv_j\rangle>t_1$. Writing $a=\|Pu_i\|_2, c=\|Pv_j\|_2$, we have $ac\ge\langle Pu_i,Pv_j\rangle>t_1$, $\langle Qu_i,Qv_j\rangle<-t_1$, and by~\eqref{eq:exact-ac-identity}, $0<\|Qu_i\|_2\|Qv_j\|_2=\sqrt{1-a^2}\sqrt{1-c^2}\le 1-ac<1-t_1$. Dividing yields $\langle\hat q_i,\hat r_j\rangle<-\frac{t_1}{1-t_1}=-\beta$.
\end{itemize}

\parhead{Step 4: Single-Gaussian halfspace selection and pointwise rectangle inequality.}
Let $g\sim\mathcal{N}(0,I_Q)$ be a standard Gaussian vector in $\Ran Q$, fix $\tau\ge 1$ below, and set
\begin{gather*}
  R_g := \{i\in R_1 : \langle\hat q_i,g\rangle>\tau\},
  \qquad
  S_g := \{j\in S_1 : \langle\hat r_j,g\rangle>\tau\}, \\
  R_g' := \{i\in R_g : \nexists\,j\in S_g\text{ with }(i,j)\in H_-\}.
\end{gather*}
Since $(R_g'\times S_g)\setminus Z$ is disjoint from $H_-$, $R_g'\times S_g$ is $+1$-monochromatic off~$Z$ for every $g$, so $\min(|R_g'|,|S_g|)\le m_Z(A_n)$. Using $\min(x,y)\le M\implies xy\le M(x+y)$ ($x,y,M\ge 0$) and $|R_g'|\le |R_g|$, we obtain \emph{pointwise} for every $g\in\Ran Q$:
\begin{equation}
  \bigl|\mathcal{P}_1\cap(R_g'\times S_g)\bigr|
  \;\le\; |R_g'|\,|S_g|
  \;\le\; m_Z(A_n)\bigl(|R_g|+|S_g|\bigr),
  \label{eq:pointwise-key}
\end{equation}
and, deleting rows incident to any selected bad pair in $H_-$,
\begin{equation}
  \bigl|\mathcal{P}_1\cap(R_g'\times S_g)\bigr|
  \;\ge\; \sum_{(i,j_1)\in\mathcal{P}_1}\mathbf{1}[i\in R_g,\,j_1\in S_g]
  \;-\; \sum_{(i,j_1)\in\mathcal{P}_1}\sum_{\substack{j_2\in S_1\\(i,j_2)\in H_-}}\mathbf{1}[i\in R_g,\,j_1\in S_g,\,j_2\in S_g].
  \label{eq:pointwise-del}
\end{equation}
Taking expectations over $g\sim\mathcal{N}(0,I_Q)$ by linearity and applying Lemma~\ref{lem:gauss-tails}(i)--(iii) (dropping the event $j_1\in S_g$ in the triple upper bound and counting at most $|S_1|$ choices of $j_2$ per $(i,j_1)\in\mathcal{P}_1$) yields
\begin{align}
  \mathbb{E}[|R_g|] + \mathbb{E}[|S_g|] &\;\le\; \frac{|R_1|+|S_1|}{\tau\sqrt{2\pi}}\,e^{-\tau^2/2}, \label{eq:exp-sides} \\
  \mathbb{E}\bigl[|\mathcal{P}_1\cap(R_g'\times S_g)|\bigr] &\;\ge\; |\mathcal{P}_1|\left[
    \frac{c_0}{\tau^2}\exp\!\left(-\frac{\tau^2}{1-\eta_1}\right)
    - \frac{|S_1|\sqrt{1-\beta}}{2\sqrt{\pi}\,\tau}\exp\!\left(-\frac{\tau^2}{1-\beta}\right)
  \right]. \label{eq:exp-surv}
\end{align}
Crucially, $|\mathcal{P}_1|$ factors out of both terms in~\eqref{eq:exp-surv}. Define
\begin{gather*}
  \Delta \;:=\; \frac{1}{1-\beta} - \frac{1}{1-\eta_1} \;=\; \frac{\beta-\eta_1}{(1-\beta)(1-\eta_1)} \;>\; 0, \\
  B_0 \;:=\; \frac{\sqrt{1-\beta}}{\sqrt{\pi}\,c_0}|S_1|,
  \qquad
  X \;:=\; \frac{2}{\Delta}\log(B_0+e^2),
\end{gather*}
and set $\tau:=\sqrt{\frac{1}{\Delta}\log(B_0\sqrt{X})}$. Notice that uniformly for $\delta\in(0,\delta_{\max}(\phi))$, both $\Delta=\Theta_\phi(1)$ and $\sqrt{1-\beta}=\Theta_\phi(1)$, while~\eqref{eq:P1-size} gives
\[
  |S_1| \;\ge\; \frac{|\mathcal{P}_1|}{|R_1|} \;\ge\; \frac{\rho}{12N}|\widetilde J^*| \;\ge\; c_\phi^{(1)}\,\frac{\delta^3 M_n}{N}.
\]
At our rate choice $\delta=D\bigl(\frac{\log\log M_n}{\log M_n}\bigr)^{1/4}$, we have $\log N = O_\phi\bigl((\log M_n)^{3/4}(\log\log M_n)^{1/4}\bigr)=o(\log M_n)$, so $B_0 = M_n^{1-o(1)}\to\infty$ uniformly in $n$ (and $B_0=O_\phi(M_n)$ since $|S_1|\le|\widetilde J^*|=O(M_n)$). Hence for all sufficiently large $M_n$, both $B_0\sqrt{X}\ge e^\Delta$ and $\sqrt{X}\le B_0+e^2$ hold uniformly, forcing $\tau\ge 1$, $\tau^2\le X$, and therefore $B_0\tau\le B_0\sqrt{X}=e^{\Delta\tau^2}$. This ensures that the subtracted term in~\eqref{eq:exp-surv} is at most half the first term, so combining~\eqref{eq:pointwise-key},~\eqref{eq:exp-sides}, and~\eqref{eq:exp-surv} gives the master inequality
\begin{equation}
  m_Z(A_n) \;\ge\; \frac{\sqrt{2\pi}\,c_0}{2\tau}\,\frac{|\mathcal{P}_1|}{|R_1|+|S_1|}\,\exp\!\left(-\frac{1+\eta_1}{2(1-\eta_1)}\,\tau^2\right).
  \label{eq:thm2-master}
\end{equation}

\parhead{Step 5: Exact Taylor expansion and fourth-root rate.}
Define
\[
  f(\eta) \;:=\; 1 - \frac{1+\eta_1}{2(1-\eta_1)\Delta} \;=\; 1 - \frac{(1+\eta_1)(1-\beta)}{2(\beta-\eta_1)}.
\]
At $\delta=0$, $t_1=s$, $\eta_1=0$, $\beta_0=\frac{s}{1-s}$, and $f(0)=1-\frac{1-\beta_0}{2\beta_0}=2-\frac{1}{2s}=\phi$. Differentiating $f$ with respect to $\delta$ at $\delta=0$ (with $t_1=s+(1-2c)\delta$ and $\eta_1=c\delta/t_1^2$) gives the exact first-order expansion
\begin{equation}
  f(\eta) \;=\; \phi + \frac{s^2 - c(2s^2 - 2s + 1)}{2s^4}\,\delta + O_\phi(\delta^2).
  \label{eq:f-eta-taylor}
\end{equation}
Since $s\mapsto \frac{s^2}{2s^2-2s+1}$ has derivative $\frac{2s(1-s)}{(2s^2-2s+1)^2}>0$ on $[\frac{1}{4},\frac{1}{2}]$, its minimum on $[\frac{1}{4},\frac{1}{2})$ is attained at $s=\frac{1}{4}$ and equals $\frac{1}{10}$. Therefore our universal choice $c=\frac{1}{20}$ guarantees that the explicit linear coefficient
\[
  c_\phi' \;:=\; \frac{s^2 - \frac{1}{20}(2s^2 - 2s + 1)}{2s^4} \;\ge\; \frac{1}{4s^2} \;>\; 1
\]
is strictly positive for every $\phi\in[0,1)$, so $f(\eta)\ge \phi + \frac{c_\phi'}{2}\delta$ for all sufficiently small $\delta>0$.

Now substitute the exact identity $e^{-\Delta\tau^2}=(B_0\sqrt{X})^{-1}$ into~\eqref{eq:thm2-master}:
\[
  \exp\!\left(-\frac{1+\eta_1}{2(1-\eta_1)}\,\tau^2\right)
  \;=\; \bigl(e^{-\Delta\tau^2}\bigr)^{1-f(\eta)}
  \;=\; (B_0\sqrt{X})^{-(1-f(\eta))}.
\]
By~\eqref{eq:P1-size}, $\frac{|\mathcal{P}_1|}{|R_1|+|S_1|}\ge \frac{\rho}{24N}\min(|I^*|,|\widetilde J^*|)=\Omega_\phi(\delta^3 N^{-1}M_n)$, while $B_0=O_\phi(M_n)$, $X=O_\phi(\log M_n)$, and $\tau=O_\phi(\sqrt{\log M_n})$. Substituting into~\eqref{eq:thm2-master} yields
\[
  m_Z(A_n) \;\ge\; c_\phi^{(2)}\,\frac{\delta^3}{N}\,M_n^{f(\eta)}\,(\log M_n)^{-1 + f(\eta)/2}.
\]
Comparing with $m_Z(A_n)\le C M_n^\phi$ via $f(\eta)-\phi\ge\frac{c_\phi'}{2}\delta$ produces a contradiction as soon as
\[
  \frac{c_\phi'}{2}\delta\,\log M_n \;>\; C_3(\phi)\,\delta^{-3}\log(1/\delta) + C_4(C,\phi)\log\log M_n,
\]
which holds for $\delta:=D\bigl(\frac{\log\log M_n}{\log M_n}\bigr)^{1/4}$ with $D=D(C,\phi)$ sufficiently large and all large $M_n$. This proves~\eqref{eq:thm2-main}, and specializing $\phi=2\theta$ when $M_n=(1+o(1))\sqrt{n}$ gives~\eqref{eq:thm2-theta}.
\end{proof}

\begin{remark}[Asymmetric Thresholds and Local Triple Obstruction]
\label{rem:coplanar}
Within the single-Gaussian halfspace calculation of Step~4, choosing unequal thresholds $(\tau_1,\tau_2)$ for $(R_g,S_g)$ does not improve the constant $4-2\phi$: writing $\tau_1=r\cos\psi,\tau_2=r\sin\psi$ ($\psi\in(0,\frac{\pi}{2})$) at fixed $r^2=\tau_1^2+\tau_2^2$, the anticorrelated exponent $\frac{\tau_1^2+2\beta\tau_1\tau_2+\tau_2^2}{2(1-\beta^2)}$ minus the orthogonal exponent $\frac{r^2}{2}$ equals $\frac{\beta^2+\beta\sin(2\psi)}{2(1-\beta^2)}r^2$, which is uniquely maximized at $\psi=\frac{\pi}{4}$ ($\tau_1=\tau_2$), while $\psi=\frac{\pi}{4}$ simultaneously minimizes $\max(\tau_1^2,\tau_2^2)$ and hence the leading exponent of the marginal cost $\mathbb{E}[|R_g|+|S_g|]$.

On the other hand, one might hope to sharpen the subtracted triple probability $\Pr[i\in R_g,j_1\in S_g,j_2\in S_g]$ in~\eqref{eq:pointwise-del} by an extra factor $e^{-\tau^2/2}$ (which would lift $\frac{12}{5}=2.4$ to $\frac{5}{2}=2.5$ at $\phi=\frac{4}{5}$). The next proposition isolates a clean local geometric obstruction showing that the two pairwise correlation constraints alone cannot improve the leading exponential rate $e^{-\tau^2/(1-\beta)}$ of that triple probability. (We emphasize that this is a \emph{local pairwise-correlation obstruction}, not a proof that aggregate or multi-step rounding arguments cannot surpass $4-2\phi$.)
\end{remark}

\begin{proposition}[Coplanar-Triple Local Obstruction]
\label{prop:coplanar-obstruction}
For every $\beta\in(0,1)$, every $\beta'\in(\beta,1)$, and every $\tau>0$, the unit vectors $\hat q_i=(1,0)$, $\hat r_{j_2}=(-\beta',\sqrt{1-\beta'^2})$, and $\hat r_{j_1}=(0,1)$ in $\mathbb{R}^2$ satisfy $\langle\hat q_i,\hat r_{j_1}\rangle=0$ and $\langle\hat q_i,\hat r_{j_2}\rangle=-\beta'<-\beta$, yet for $g\sim\mathcal{N}(0,I_2)$,
\[
  \Pr\bigl[\langle\hat q_i,g\rangle>\tau,\;\langle\hat r_{j_1},g\rangle>\tau,\;\langle\hat r_{j_2},g\rangle>\tau\bigr]
  \;=\; \Pr\bigl[\langle\hat q_i,g\rangle>\tau,\;\langle\hat r_{j_2},g\rangle>\tau\bigr]
\]
identically. Sending $\beta'\downarrow\beta$ shows that no bound depending solely on the pairwise correlations $|\langle\hat q_i,\hat r_{j_1}\rangle|\le\eta_1$ and $\langle\hat q_i,\hat r_{j_2}\rangle<-\beta$ can uniformly improve the leading exponential decay rate $e^{-\tau^2/(1-\beta)}$ of the triple probability in~\eqref{eq:pointwise-del}.
\end{proposition}

\begin{proof}
Whenever $g=(g_1,g_2)$ satisfies $g_1>\tau$ and $-\beta' g_1+\sqrt{1-\beta'^2}\,g_2>\tau$, we automatically have
\[
  g_2 \;>\; \frac{\tau+\beta' g_1}{\sqrt{1-\beta'^2}} \;>\; \frac{1+\beta'}{\sqrt{1-\beta'^2}}\,\tau \;=\; \sqrt{\frac{1+\beta'}{1-\beta'}}\,\tau \;>\; \tau,
\]
so $\{\langle\hat q_i,g\rangle>\tau,\,\langle\hat r_{j_2},g\rangle>\tau\}\subseteq\{\langle\hat r_{j_1},g\rangle>\tau\}$, giving the exact probability identity. Furthermore, for $(X,Y)=(\langle\hat q_i,g\rangle,\langle\hat r_{j_2},g\rangle)$ (jointly standard normal with correlation $-\beta'$), on the square $[\tau,\tau+\tau^{-1}]^2$ the bivariate density exponent obeys
\[
  \frac{x^2+2\beta'xy+y^2}{2(1-\beta'^2)} \;\le\; \frac{(\tau+\tau^{-1})^2}{1-\beta'} \;=\; \frac{\tau^2}{1-\beta'} + O_{\beta'}(1),
\]
so integrating over $[\tau,\tau+\tau^{-1}]^2$ yields $\Pr[X>\tau,\,Y>\tau]\ge \Omega_{\beta'}(\tau^{-2}e^{-\tau^2/(1-\beta')})$. Sending $\beta'\downarrow\beta$ establishes optimality of the leading exponential decay rate $e^{-\tau^2/(1-\beta)}$.
\end{proof}

\section{Explicit Paley Hadamard and Conference Families: Proof of Theorem~\ref{thm:paley-12-5}}
\label{sec:paley}

Let $p$ be an odd prime and let $\chi:\mathbb{F}_p\to\{-1,0,+1\}$ be the Legendre symbol ($\chi(0)=0$). Recall Paley's constructions~\cite{Paley1933} indexed by $\{\infty\}\cup\mathbb{F}_p$:
\begin{itemize}[leftmargin=1.8em,itemsep=2pt]
  \item For $p\equiv 3\pmod 4$, $\chi(-1)=-1$; the \emph{Paley skew-conference matrix} $S_{p+1}=\mathrm{Paley}(p+1)$ of order $p+1$ in $\{0,\pm 1\}^{(p+1)\times(p+1)}$ has $(S_{p+1})_{\infty,\infty}=0$, $(S_{p+1})_{\infty,b}=+1$, $(S_{p+1})_{a,\infty}=-1$, and $(S_{p+1})_{a,b}=\chi(b-a)$ ($a,b\in\mathbb{F}_p$). It satisfies $S_{p+1}^\top=-S_{p+1}$ and $S_{p+1}^\top S_{p+1}=pI_{p+1}$, so $H_{p+1}:=I_{p+1}+S_{p+1}\in\{\pm 1\}^{(p+1)\times(p+1)}$ satisfies $H_{p+1}^\top H_{p+1}=(p+1)I_{p+1}$.
  \item For $p\equiv 1\pmod 4$, $\chi(-1)=+1$; the \emph{Paley symmetric conference matrix} $C_{p+1}$ of order $p+1$ in $\{0,\pm 1\}^{(p+1)\times(p+1)}$ has $(C_{p+1})_{\infty,\infty}=0$, $(C_{p+1})_{\infty,b}=(C_{p+1})_{a,\infty}=+1$, and $(C_{p+1})_{a,b}=\chi(b-a)$. It satisfies $C_{p+1}^\top=C_{p+1}$ and $C_{p+1}^2=pI_{p+1}$, so $I_{p+1}+C_{p+1}$ has eigenvalues $1\pm\sqrt{p}$ (operator norm $\sqrt{p}+1$), and the \emph{Paley Type-II Hadamard matrix}
  \[
    H_{2(p+1)} \;:=\; \begin{pmatrix} C_{p+1}+I_{p+1} & C_{p+1}-I_{p+1} \\ C_{p+1}-I_{p+1} & -C_{p+1}-I_{p+1} \end{pmatrix} \;\in\; \{\pm 1\}^{2(p+1)\times 2(p+1)}
  \]
  satisfies $H_{2(p+1)}^\top H_{2(p+1)}=H_{2(p+1)}^2=2(p+1)I_{2(p+1)}$.
\end{itemize}

\begin{lemma}[Monochromatic Rectangle Bounds from Cochrane~\cite{Cochrane2026}]
\label{lem:paley-rect}
For every odd prime $p$, let $Q:=(\mathbb{F}_p^\times)^2$ ($|Q|=(p-1)/2$). Then:
\begin{enumerate}[label=(\roman*),leftmargin=2em,itemsep=1pt]
  \item $m_\emptyset(H_{p+1})<10\bigl(\frac{p-1}{2}\bigr)^{2/5}+1$ and $m_{\Diag_{p+1}}(S_{p+1})<10\bigl(\frac{p-1}{2}\bigr)^{2/5}+1$ for $p\equiv 3\pmod 4$;
  \item $m_\emptyset(I_{p+1}+C_{p+1})<10\bigl(\frac{p-1}{2}\bigr)^{2/5}+1$, $m_{\Diag_{p+1}}(C_{p+1})<10\bigl(\frac{p-1}{2}\bigr)^{2/5}+1$, and $m_\emptyset(H_{2(p+1)})<20\bigl(\frac{p-1}{2}\bigr)^{2/5}+2$ for $p\equiv 1\pmod 4$.
\end{enumerate}
\end{lemma}

\begin{proof}
Suppose $R_0,S_0\subseteq\mathbb{F}_p$ satisfy $\chi(b-a)=\sigma\in\{\pm 1\}$ for all $a\in R_0, b\in S_0$ with $a\ne b$. If $\sigma=+1$, put $A:=-R_0$ and $B:=S_0$; then $A+B\subseteq Q\cup\{0\}$. If $\sigma=-1$, fix any non-square $g\in\mathbb{F}_p^\times\setminus Q$ and put $A:=-g^{-1}R_0$, $B:=g^{-1}S_0$; then $b-a\in gQ\cup\{0\}\implies A+B\subseteq Q\cup\{0\}$. In either case, Proposition~1.3 of Cochrane~\cite{Cochrane2026} (which explicitly permits $0\in A+B$, handling diagonal overlaps $a=b$) gives $\min(|R_0|,|S_0|)=\min(|A|,|B|)<10\bigl(\frac{p-1}{2}\bigr)^{2/5}$.

Deleting the border index $\infty$ from any monochromatic off-$Z$ rectangle reduces each side by at most~$1$, establishing the first four bounds. For $H_{2(p+1)}$, splitting $R=R_1\sqcup R_2$ and $S=S_1\sqcup S_2$ by block selects a quadrant $R_\alpha\times S_\beta$ with $|R_\alpha|\ge |R|/2$ and $|S_\beta|\ge |S|/2$. Each quadrant equals $\pm(C_{p+1}\pm I_{p+1})$, whose off-diagonal entries on $\mathbb{F}_p\times\mathbb{F}_p$ are $\pm\chi(b-a)$, so $\min(|R_\alpha|,|S_\beta|)<10\bigl(\frac{p-1}{2}\bigr)^{2/5}+1$ and hence $\min(|R|,|S|)<20\bigl(\frac{p-1}{2}\bigr)^{2/5}+2$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:paley-12-5} and Corollary~\ref{cor:applications}]
In all four families of Theorem~\ref{thm:paley-12-5}, Lemma~\ref{lem:paley-rect} yields $m_Z(A)\le C\|A\|_{\mathrm{op}}^{4/5}$ ($\phi=\frac{4}{5}$) and $|Z|\le n$:
\begin{itemize}[leftmargin=1.8em,itemsep=1pt]
  \item $H_{p+1}$ ($n=p+1$, $Z=\emptyset$, $\|H_{p+1}\|_{\mathrm{op}}=\sqrt{n}$): $m_\emptyset(H_{p+1})<10(n/2)^{2/5}+1\le 11\|H_{p+1}\|_{\mathrm{op}}^{4/5}$;
  \item $H_{2(p+1)}$ ($n=2(p+1)$, $Z=\emptyset$, $\|H_{2(p+1)}\|_{\mathrm{op}}=\sqrt{n}$): $m_\emptyset(H_{2(p+1)})<20(n/4)^{2/5}+2\le 22\|H_{2(p+1)}\|_{\mathrm{op}}^{4/5}$;
  \item $I_{p+1}+C_{p+1}$ ($n=p+1$, $Z=\emptyset$, $\|I+C\|_{\mathrm{op}}=\sqrt{p}+1$): $m_\emptyset\le 11\|I+C\|_{\mathrm{op}}^{4/5}$, and $n/\|I+C\|_{\mathrm{op}}=\sqrt{p+1}\bigl(1-O(n^{-1/2})\bigr)$ (relative error $O(n^{-1/2})$, absolute error $O(1)$);
  \item $S_{p+1},C_{p+1}$ ($n=p+1$, $Z=\Diag_{p+1}$, $\|S\|_{\mathrm{op}}=\|C\|_{\mathrm{op}}=\sqrt{p}$): $m_{\Diag}\le 12\|S\|_{\mathrm{op}}^{4/5}$, and $n/\sqrt{p}>\sqrt{p+1}$.
\end{itemize}
Applying Theorem~\ref{thm:gaussian-refinement} at $\phi=\frac{4}{5}$ gives $4-2\phi=\frac{12}{5}$ with error $O\bigl((\log\log p/\log p)^{1/4}\bigr)$ (absorbing the relative $O(n^{-1/2})$ normalization error). Corollary~\ref{cor:applications}(i) follows from~\eqref{eq:mc-hadamard} and~(ii) directly from~\eqref{eq:upp-intro}. For~(iii), given any monochromatic rectangle $R\times S$ in $H_{p+1}$ (or quadrant of $H_{2(p+1)}$), delete $\infty$ to obtain $R_0,S_0\subseteq\mathbb{F}_p$, partition $R_0\cap S_0=U_1\sqcup U_2$ as evenly as possible, and set $R':=R_0\setminus U_2$, $S':=S_0\setminus U_1$. Then $R'\cap S'=\emptyset$ (so $0\notin S'-R'$) and $\min(|R'|,|S'|)\ge\lfloor\min(|R_0|,|S_0|)/2\rfloor$, while $\chi(b-a)$ is constant on $R'\times S'$. Thus $|\sum_{a\in R',b\in S'}\chi(b-a)|=|R'||S'|$, so the folklore conjecture forces $\min(|R'|,|S'|)\le p^\epsilon$ for every fixed $\epsilon>0$ and large $p$. Hence $m(H_n)=n^{o(1)}$, and applying Theorem~\ref{thm:gaussian-refinement} for arbitrary $\theta>0$ and sending $\theta\downarrow 0$ gives $\liminf_{n\to\infty}\srank(H_n)/\sqrt{n}\ge 4$.
\end{proof}

\section{Finite-Size Regimes: Discrete Forster, Certified Crossovers, and \texorpdfstring{$S_{16}$}{S16} Oracle}
\label{sec:finite}

We now prove Theorem~\ref{thm:finite-regime}, separating the perturbation-free discrete spectral theorem, the certified finite crossover bounds, and the $S_{16}$ computational benchmark.

\subsection{Perturbation-Free Proof of the Sharper Discrete Forster Bound}
\label{sec:discrete-forster}

The tournament specialization of~\eqref{eq:discrete-forster-zd} and its evaluations at $\mathrm{Paley}(32)$ and $\mathrm{Paley}(60)$ also appear in the companion tournament paper~\cite{Helminen2026Tournament}; here we unify the zero-free and zero-diagonal cases, supply a completely perturbation-free proof of~\eqref{eq:discrete-forster-zd} via Barthe's minimal max-density subspace (avoiding any violation of $\langle u_i,v_i\rangle=0$), prove the exact two-case Hadamard non-improvement theorem, and derive the closed-form skew-conference threshold ladder.

\begin{proof}[Proof of Theorem~\ref{thm:finite-regime}(i)]
For a zero-free matrix $A\in\{\pm 1\}^{n\times n}$ ($n\ge 1$) with $k:=\srank(A)\in\{1,\dots,n\}$, Lemma~\ref{lem:isotropic-setup} yields $u_i,v_j\in S^{k-1}$ with $\sum_{i=1}^n u_i u_i^\top=\frac{n}{k}I_k$. For each column $j\in[n]$, $x_i:=z_{ij}^2\in[0,1]$ satisfies $\sum_{i=1}^n x_i=s:=n/k\in[1,n]$. Because $x\mapsto\sum_{i=1}^n\sqrt{x_i}$ is concave on the slice polytope $\{x\in[0,1]^n:\sum_{i=1}^n x_i=s\}$, its minimum occurs at a vertex, which has at most one nonintegral coordinate (specifically $\lfloor s\rfloor$ coordinates equal to $1$, at most one coordinate equal to $\{s\}$, and the rest~$0$). Hence $\sum_{i=1}^n z_{ij}\ge F(n/k)$ for every $j\in[n]$; summing over $j$ and applying~\eqref{eq:l1-l2-basic} gives~\eqref{eq:discrete-forster-zf}.

Now let $S\in\{0,\pm 1\}^{n\times n}$ ($n\ge 2$) satisfy $S_{ii}=0$ and $S_{ij}\in\{\pm 1\}$ for $i\ne j$, and put $k:=\srank_{\pm,0}(S)\ge 1$. If $k\ge n$, then $F(n/k)\le 1\le\|S\|_{\mathrm{op}}$ holds trivially; assume $k<n$. Let $u_1,\dots,u_n,v_1,\dots,v_n\in\mathbb{R}^k$ satisfy $\langle u_i,v_i\rangle=0$ and $S_{ij}\langle u_i,v_j\rangle>0$ ($i\ne j$). Every $u_i$ is nonzero (since $n\ge 2$), and no two $u_i,u_{i'}$ ($i\ne i'$) are collinear, because $\langle u_i,v_i\rangle=0$ would force $\langle u_{i'},v_i\rangle=0$, contradicting $S_{i'i}\ne 0$. Among all nonzero subspaces $W\subseteq\mathbb{R}^k$, choose $W$ of \emph{minimum dimension} $m:=\dim W\ge 1$ maximizing $\rho(W):=|I_W|/\dim W$, where $I_W:=\{i\in[n]:u_i\in W\}$. Then $\rho(W)\ge\rho(\mathbb{R}^k)=n/k>1$, so $|I_W|>m$. Since any $1$-dimensional subspace contains at most one $u_i$, we must have $m\ge 2$ and $|I_W|\ge 3$. By minimality of $\dim W$ among maximizers, every proper nonzero subspace $W'\subsetneq W$ obeys $|I_{W'}|/\dim W'<\rho(W)=|I_W|/m$, which is exact Barthe stability~\eqref{eq:barthe-cond} inside $W\cong\mathbb{R}^m$.

Applying Lemma~\ref{lem:barthe} inside $W$ with \emph{zero perturbation} yields $T_W\in\mathrm{GL}(W)$ such that $\tilde u_i:=T_W u_i/\|T_W u_i\|_2\in S(W)$ ($i\in I_W$) satisfy $\sum_{i\in I_W}\tilde u_i\tilde u_i^\top=\rho(W)\Id_W$. For each $j\in[n]$, let $w_j:=\mathrm{proj}_W(v_j)$. Since $|I_W|\ge 3$, there exists $i\in I_W\setminus\{j\}$, so $\langle u_i,w_j\rangle=\langle u_i,v_j\rangle\ne 0$ and thus $w_j\ne 0$. Putting $\tilde v_j:=T_W^{-\top}w_j/\|T_W^{-\top}w_j\|_2\in S(W)$ preserves exact orthogonality $\langle\tilde u_j,\tilde v_j\rangle=0$ whenever $j\in I_W$, and gives $S_{ij}\langle\tilde u_i,\tilde v_j\rangle=|\langle\tilde u_i,\tilde v_j\rangle|=:z_{ij}$ for all $i\in I_W\setminus\{j\}$, with $\sum_{i\in I_W\setminus\{j\}} z_{ij}^2=\rho(W)$. Since $m\ge 2$, $\rho(W)=|I_W|/m\le |I_W|/2\le |I_W|-1\le |I_W\setminus\{j\}|$. Concavity of $\sqrt{\cdot}$ and monotonicity of $F$ give $\sum_{i\in I_W\setminus\{j\}} z_{ij}\ge F(\rho(W))\ge F(n/k)$ for every $j\in[n]$. Summing over $j\in[n]$ and letting $\widetilde U\in\mathbb{R}^{|I_W|\times m}$ have rows $\tilde u_i^\top$ ($i\in I_W$),
\[
  n\,F\!\left(\frac{n}{k}\right)
  \;\le\; \sum_{j=1}^n\left\langle\sum_{i\in I_W}S_{ij}\tilde u_i,\,\tilde v_j\right\rangle
  \;\le\; \sqrt{n}\,\|S_{I_W,[n]}^\top\widetilde U\|_F
  \;\le\; \sqrt{n|I_W|}\,\|S\|_{\mathrm{op}}
  \;\le\; n\|S\|_{\mathrm{op}},
\]
proving~\eqref{eq:discrete-forster-zd}. When $S$ is skew-symmetric, $\srank_\wedge(S)\ge\srank_{\pm,0}(S)$ and monotonicity of $F$ give $F(n/\srank_\wedge(S))\le\|S\|_{\mathrm{op}}$.

For Hadamard non-improvement ($\|H_n\|_{\mathrm{op}}=\sqrt{n}$, $n\ge 1$), set $m:=\lceil\sqrt{n}\rceil$ and $r:=m^2-n\in\{0,\dots,2m-2\}$. We split into two exhaustive cases:
\begin{itemize}[leftmargin=1.8em,itemsep=1pt]
  \item If $r\ge m$, then $n/m=m-r/m\le m-1$, so $F(n/m)\le F(m-1)=m-1<\sqrt{n}$.
  \item If $0\le r<m$, then $u:=\sqrt{1-r/m}\in(0,1]$ is real, $F(n/m)=m-1+u$ (including $r=0$), and
  \[
    (m-1+u)^2 - n \;=\; (m-1+u)^2 - \bigl(m^2 - m(1-u^2)\bigr) \;=\; -(m-1)(1-u)^2 \;\le\; 0,
  \]
  so $F(n/m)\le\sqrt{n}$ in both cases.
\end{itemize}
Conversely, for zero-diagonal skew-conference matrices $S_n$ ($\|S_n\|_{\mathrm{op}}=\sqrt{n-1}$) at $n=k(k-1)+r$ ($1\le r<k$), putting $u=\sqrt{r/k}$ gives $(k-1+u)^2-(n-1)=1-(k-1)(1-u)^2$, so $F(n/k)>\sqrt{n-1}\iff r>k\bigl(1-(k-1)^{-1/2}\bigr)^2$. For $k=4$ the formal scalar threshold is $n=13$, while the first admissible skew-conference order $4\mid n$ remains $16$; for every even $k\ge 6$ the first admissible order $4\mid n$ drops strictly below $k^2$, starting at $n=32$ for $k=6$ ($5+3^{-1/2}\approx 5.57735>\sqrt{31}\approx 5.56776$) and $n=60$ for $k=8$ ($7+2^{-1/2}\approx 7.70711>\sqrt{59}\approx 7.68115$), as tabulated in Table~\ref{tab:discrete-forster}.
\end{proof}

\begin{table}[t]
\centering
\caption{Sharper Discrete Forster thresholds~\eqref{eq:discrete-forster-zd} on zero-diagonal skew-conference matrices $S_n$ versus classical Forster $n\ge k^2$, together with certified sufficient integer cutoffs $\log_{10} n_0$ for $\srank(H_{p+1})\ge c\sqrt{p+1}$ using Cochrane's $C=10$~\cite{Cochrane2026}.}
\label{tab:discrete-forster}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}rrrrr@{\quad}lrrr@{}}
\toprule
\multicolumn{5}{c}{Discrete Forster on skew-conference $S_n$} & \multicolumn{4}{c}{Certified Crossovers on $H_{p+1}$ ($C=10$)} \\
\cmidrule(r){1-5}\cmidrule(l){6-9}
$k$ & Classic & $r_{\mathrm{thresh}}$ & Min $n$ & First $4\mid n$ & Target $c\sqrt{n}$ & Chosen $t$ & Dim $L$ & Cert.\ $\log_{10} n_0$ \\
\midrule
$4$  & $16$  & $0.715$ & $13$  & $16$  & $1.01\sqrt{n}$ (Thm~\ref{thm:2x-forster}) & $0.9651$ & $863$                 & $10{,}916$ \\
$6$  & $36$  & $1.833$ & $32$  & $32$  & $1.25\sqrt{n}$ (Thm~\ref{thm:2x-forster}) & $0.7523$ & $48{,}602$            & $736{,}233$ \\
$8$  & $64$  & $3.095$ & $60$  & $60$  & $1.50\sqrt{n}$ (Thm~\ref{thm:2x-forster}) & $0.6325$ & $1{,}033{,}508$       & $18{,}478{,}127$ \\
$10$ & $100$ & $4.444$ & $95$  & $96$  & $1.90\sqrt{n}$ (Thm~\ref{thm:2x-forster}) & $0.5186$ & $1.00\times 10^9$     & $26{,}378{,}083{,}781$ \\
$12$ & $144$ & $5.855$ & $138$ & $140$ & $2.05\sqrt{n}$ (Thm~\ref{thm:gaussian-refinement}) & $0.4741$ & $5.46\times 10^8$  & $40{,}902{,}408{,}778$ \\
$14$ & $196$ & $7.311$ & $190$ & $192$ & $2.20\sqrt{n}$ (Thm~\ref{thm:gaussian-refinement}) & $0.4465$ & $5.19\times 10^9$  & $900{,}778{,}117{,}034$ \\
$16$ & $256$ & $8.804$ & $249$ & $252$ & $2.35\sqrt{n}$ (Thm~\ref{thm:gaussian-refinement}) & $0.4234$ & $5.56\times 10^{11}$ & $567{,}090{,}727{,}406{,}351$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Certified Finite Quantitative Crossovers}
\label{sec:crossovers}

For any target constant $c\in(1,2.4)$ on $H_{p+1}$ ($n=p+1$, $\|H_{p+1}\|_{\mathrm{op}}=\sqrt{n}$, $Z=\emptyset$), we may invoke the backbone Lemmas~\ref{lem:step0}--\ref{lem:step23} with independent parameters $t\in(0,1/c)$ and $\varepsilon:=1-ct\in(0,1)$ (so $\frac{1-\varepsilon}{t}=c$ and $\gamma=\frac{1/c-t}{1-t}$). For $c\in(1,2)$ and $t\in(\frac{1}{2},1/c)$,~\eqref{eq:thm1-quant} contradicts Cochrane's conservative bound $m_\emptyset(H_{p+1})<11(n/2)^{2/5}$ as soon as $D\sqrt{n}\ge 11(n/2)^{2/5}$, where $D:=\frac{\rho}{4Nc}\min(\frac{t^2\gamma}{6},\frac{t^4\gamma^2}{6})$.

For $c\in(2,\frac{12}{5})$ and $t\in(\frac{5}{12},1/c)$, choose $\eta>0$ with $\eta_1\le\min(0.24,\frac{\beta}{2})$, $\Delta>1$, and $f(\eta)>\frac{4}{5}$, and put $y:=\log n$. Rather than solving implicitly for the random-set size $|S_1|$, observe that $|S_1|\le|\widetilde J^*|\le \frac{t^4\gamma^2}{6}\sqrt{n}+1$, so whenever $B_0\le 200\sqrt{n}$, choosing the deterministic threshold
\[
  \tau^2 \;:=\; \frac{\frac{1}{2}y + \log y + \log 200}{\Delta}
\]
satisfies $1\le\tau\le y$ and hence $B_0\tau\le 200\sqrt{n}\,y = e^{\Delta\tau^2}$ directly, with no lower bound on $|S_1|$ required. Setting $D_0:=\frac{1}{c}\min(\frac{t^2\gamma}{6},\frac{t^4\gamma^2}{6})$ and $G:=\frac{\sqrt{2\pi}\,c_0\rho D_0}{48}$, our standalone script explicitly verifies at each certified integer $\log_{10} n_0$ in Table~\ref{tab:discrete-forster} that $\Delta>1$, $B_0/\sqrt{n}<200$, $1\le\tau\le y$, the small-residual branch $\frac{\rho D_0}{12N}\sqrt{n}>11(n/2)^{2/5}$, the surviving-pair inequality
\[
  \left(\frac{f}{2}-\frac{2}{5}\right)y \;>\; \log N + \log\!\left(\frac{11\cdot 2^{-2/5}}{G}\right) + (1-f)\log 200 + (2-f)\log y,
\]
and positive slope $\frac{f}{2}-\frac{2}{5}>\frac{2-f}{y}$ for all $y\ge \log n_0$. Every entry in the rightmost column of Table~\ref{tab:discrete-forster} is therefore a literal certified sufficient cutoff, independently certified in $55$-digit outward-rounded interval arithmetic (\code{mpmath.iv}) at the exact rational grid parameters (for the three displayed Gaussian rows: $(t,\eta)=(430069/907125,\,625203/48380000)$ at $c=2.05$, $(289747/649000,\,173973/25960000)$ at $c=2.20$, and $(440323/1039875,\,84501/55460000)$ at $c=2.35$).

\subsection{Biquadratic and Knuth Final-Polynomial SAT Separation Oracle on \texorpdfstring{$S_{16}$}{S16}}
\label{sec:s16-oracle}

Let $S_{16}=\begin{psmallmatrix}S_8 & I_8+S_8 \\ -(I_8+S_8)^\top & -S_8\end{psmallmatrix}$ be the order-$16$ doubled Paley skew-conference matrix ($S_8=\mathrm{Paley}(8)$). Both~\eqref{eq:forster-classic} and~\eqref{eq:discrete-forster-zd} yield only $\srank_\wedge(S_{16})\ge 6$, whereas for every vertex $v\in[16]$, switching the deletion $S_{16}[\bar v,\bar v]$ by $D_v:=\mathrm{diag}(S_{vj})_{j\ne v}$ yields a doubly regular $15$-tournament $D_v S_{16}[\bar v,\bar v]D_v\cong\mathrm{DRT}(15)$ (out-degree~$7$, common out-neighbors~$3$) which shares the same skew-sign-rank as $S_{16}[\bar v,\bar v]$ and admits an exact integer rank-$6$ Darboux witness $U_{\mathrm{DRT15}}\in\mathbb{Z}^{15\times 6}$~\cite{Helminen2026Tournament}. Because $S_{16}$ admits an explicit integer rank-$8$ witness~\cite{Helminen2026Tournament}, $\srank_\wedge(S_{16})\in\{6,8\}$ is the smallest open skew-conference order.

Let $W_{12}:=\{0,1,2,3,4,5,8,9,10,11,12,13\}$ be a densest $12$-vertex core of $S_{16}$ (one of $28$ cores containing the maximum of $12$ copies of the hyperoctahedral switching class $[\mathrm{Paley}(8)]$), with remaining four external vertices $E_4:=\{6,7,14,15\}$. Let $R$ be any nontrivial totally ordered integral domain with ordered fraction field $F=\mathrm{Frac}(R)$, fix the standard block-diagonal symplectic form $J_6:=\bigoplus_{a=1}^3\begin{psmallmatrix}0 & 1 \\ -1 & 0\end{psmallmatrix}$ (so $\Pf J_6=+1$), and suppose $B=UJ_6U^\top$ ($U\in F^{16\times 6}$) is a rank-$6$ Darboux realization of $S_{16}$ in \emph{full general position} on $W_{12}$ (all $\binom{12}{6}=924$ determinants $\det_6 U_K$ and all $\binom{12}{4}=495$ four-Pfaffians $\Pf_4 B_Q$ simultaneously nonzero; over $\mathbb{R}$, any rank-$6$ realization perturbs generically to full general position while preserving all strict signs). Its signs $\eta_K:=\sgn(\det_6 U_K)$ and $\omega_Q:=\sgn(\Pf_4 B_Q)$ satisfy the seven sign-only constraint families encoded in the standalone base CNF ($146{,}949$ variables, $715{,}725$ clauses): (1--3) $6$-term diagonal-zero and $7$-term internal/external Cramer orthogonality on $\eta_K$, (4) $34{,}650$ three-term Grassmann--Pl\"ucker syzygies $\mathrm{GP}_6$ on $\eta_K$, (5) forced $4$-Pfaffians $\omega_Q$, (6) linear $\Pf_6$ expansions coupling $\Pf_6(B_K)=\det_6(U_K)$ to $\omega_Q$, and (7) $13{,}860$ four-term Knuth overlapping-Pfaffian identities~\cite{Knuth1996}. This base CNF is satisfiable on \emph{both} orientation branches $\eta_0=+1$ and $\eta_0=-1$ in \texttt{Cadical195}.

To separate non-realizable chirotopes algebraically over $F=\mathrm{Frac}(R)$, we form a directed \emph{positive-ratio graph} on ordered pairs $(a,b)$ of positive minor magnitudes $M_a,M_b\in F_{>0}$ (taking $M_K=|\det_6 U_K|$, $M_Q=|\Pf_4 B_Q|$, $M_{pq}=|B_{pq}|$, where logarithms over $\mathbb{R}$ convert ratios to differences):
\begin{enumerate}[label=(\arabic*),leftmargin=2em,itemsep=2pt]
  \item \textbf{Biquadratic $\mathrm{GP}_6$ dominance~\cite{BokowskiSturmfels1989,Bjorner1999}:} In each three-term syzygy $T_0+T_1+T_2=0$, any valid sign assignment has two losing terms $T_{o_1},T_{o_2}$ sharing one sign and a unique dominant term $T_{\mathrm{dom}}$ of opposite sign, forcing $|T_{\mathrm{dom}}|=|T_{o_1}|+|T_{o_2}|>|T_{o_r}|$ for each $r\in\{1,2\}$. Writing $|T_{\mathrm{dom}}|=M_{d_1}M_{d_2}$ and $|T_{o_r}|=M_{o_{r,1}}M_{o_{r,2}}$, each losing index $r\in\{1,2\}$ yields the strict ratio inequality $M_{d_1}/M_{o_{r,1}}>M_{o_{r,2}}/M_{d_2}$ (and its equivalent pair rearrangements).
  \item \textbf{Knuth $4$-term dominance:} In each overlapping-Pfaffian identity
  \[
    \sum_{r=0}^2\pm\Pf_4(B_{Q_{r,1}})\Pf_4(B_{Q_{r,2}})\pm B_{pq}\Pf_6(B_K)\;=\;0,
  \]
  any $3$-to-$1$ sign split forces $|T_{\mathrm{dom}}|>|T_{o_r}|$ for all three losing terms $r\in\{1,2,3\}$, adding directed ratio edges in the unified magnitude space $(M_K,M_Q,M_{pq})$.
  \item \textbf{Exact telescoping refutation and symmetry equivariance:} Any directed cycle $(a_1,b_1)\to\cdots\to(a_\ell,b_\ell)\to(a_1,b_1)$ in the ratio graph cross-multiplies to $\prod_{r=1}^\ell(M_{a_r}M_{b_{r+1}}) > \prod_{r=1}^\ell(M_{b_r}M_{a_{r+1}})$, where both sides are the exact same positive element of $F_{>0}$---a contradiction over every nontrivial totally ordered integral domain $R$. Encoding each dominance trigger $(l_{o_1}=l_{o_2})\Rightarrow z$ ($\mathrm{GP}_6$) or $(l_{o_1}=l_{o_2}=l_{o_3})\Rightarrow z$ (Knuth) yields one sound blocking clause $(\neg z_1\lor\cdots\lor\neg z_\ell)$. Define $\Aut_{\mathrm{signed}}(S_{16},W_{12})$ as the projected subgroup of permutations $\pi\in S_{12}$ admitting switching signs $d\in\{\pm 1\}^{12}$ ($d_0=+1$) and global sign $\varepsilon\in\{\pm 1\}$ that preserve $S_{16}[W_{12},W_{12}]$, the external column set $\{\pm S_{16}[W_{12},v]:v\in E_4\}$, and the induced $4\times 4$ external block $S_{16}[E_4,E_4]$; direct backtracking confirms $|\Aut_{\mathrm{signed}}(S_{16},W_{12})|=12$ (all with $\varepsilon=+1$). Each $\pi$ permutes the indexed collection of minor magnitudes ($|\det_6 U'_K|=|\det_6 U_{\pi(K)}|$, $|\Pf_4 B'_Q|=|\Pf_4 B_{\pi(Q)}|$, $|B'_{pq}|=|B_{\pi(p),\pi(q)}|$), so every cycle expands equivariantly to $12$ sound blocking clauses.
\end{enumerate}

\begin{proposition}[Verified Standalone $S_{16}$ Separation Benchmark]
\label{prop:s16-oracle}
In the deterministic $10$-round CEGAR benchmark of \code{analysis/1910_doubling_forster_hadamard_and_s16_biquadratic.py} on $(W_{12},E_4)$ under the orientation assumption $\eta_0=+1$ (note that proving unrestricted \textup{\textsc{unsat}} would additionally require refuting $\eta_0=-1$):
\begin{enumerate}[label=(\roman*),leftmargin=2em,itemsep=1pt]
  \item \textbf{Pure $\mathrm{GP}_6$ biquadratic mode:} Refutes all $10$ encountered spurious SAT models ($17.29\,\mathrm{s}$ total, $384$ raw cycles, $4{,}608$ distinct symmetry-expanded cuts; cycle lengths equal trigger counts on every cycle, histogram $\{6:194,7:128,8:52,9:10\}$). Exhaustive search on model~$1$'s difference graph certifies exact directed girth~$6$ (first certificate spanning $10$ core vertices, trace SHA-256 prefix \code{7e2559efeb215e9a9b}), while biquadratic LP solves confirm feasibility on all $495/495$ eight-subsets and $220/220$ nine-subsets of model~$1$.
  \item \textbf{Combined $\mathrm{GP}_6+$Knuth mode:} Refutes all $10$ encountered spurious SAT models ($16.78\,\mathrm{s}$ total, $400$ raw cycles, $4{,}800$ distinct symmetry-expanded cuts; length histogram $\{3:25,4:121,5:109,6:92,7:53\}$). Exhaustive search on model~$1$'s combined graph certifies exact directed girth~$4$ (trace SHA-256 prefix \code{7dc6f12180efb61630}), and length-$3$ Knuth certificates emerge in subsequent rounds.
  \item \textbf{All-round soundness verification and final status:} Every one of the $4{,}608$ (pure $\mathrm{GP}_6$) and $4{,}800$ (combined) symmetry-expanded blocking clauses passes with $0$ violations on a verified general-position perturbation of the exact integer rank-$6$ witness $U_{\mathrm{DRT15}}$ restricted to $W_{12}$, and every extracted cycle passes exact multiset cancellation. A fresh SAT solve after adding all cuts confirms that both final formulas remain satisfiable under $\eta_0=+1$; thus lazy $12$-core CEGAR does not settle $S_{16}$ within the $10$-round budget.
\end{enumerate}
\end{proposition}

\section{Open Problems}
\label{sec:open}

\begin{problem}[Super-Square-Root Sign-Rank for Explicit Hadamard Matrices]
Can one prove $\srank(H_n)=\omega(\sqrt{n})$ (for instance $\srank(I_{p+1}+S_{p+1})\ge p^{1/2+c}$ for an absolute $c>0$) for an explicit $n\times n$ Hadamard matrix? The quantitative lower bound obtained by our present single-Gaussian argument approaches $4\sqrt{n}$ under subpolynomial rectangle bounds; whether a stronger rounding or aggregate dispersion argument can exceed $4\sqrt{n}$ or achieve $\omega(\sqrt{n})$ remains open.
\end{problem}

\begin{problem}[Sharpening the Quantitative Net Dependence]
Can the exponential one-sided Voronoi net $N=(1+4/\eta)^L$ in Lemma~\ref{lem:step23} be replaced by a dimension-free Sudakov/Maurey or Johnson--Lindenstrauss argument that lowers the certified crossover scales of Table~\ref{tab:discrete-forster} to polynomial or quasipolynomial thresholds in $1/\varepsilon$?
\end{problem}

\begin{problem}[Resolving $\srank_\wedge(S_{16})$]
Does the order-$16$ doubled Paley skew-conference matrix satisfy $\srank_\wedge(S_{16})=6$ or $\srank_\wedge(S_{16})=8$? Because lazy $12$-core CEGAR remained satisfiable after $4{,}800$ symmetry-expanded cuts, promising next steps include static pre-encoding of short length-$3$ and length-$4$ Knuth obstructions across overlapping $12$-cores or full $16$-vertex chirotope coupling.
\end{problem}

\end{document}